\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
\fi
\usepackage[a4paper,left=26mm,right=26mm,top=24.5mm,bottom=24.5mm,headheight=23pt,headsep=8mm]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor}
\usepackage{fancyhdr,titlesec}
\usepackage[bookmarksnumbered=true,linktoc=all]{hyperref}
\usepackage{bookmark,needspace}
\usepackage{array}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{5\baselineskip}}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1}
\definecolor{accent}{HTML}{155967}
\definecolor{ink}{HTML}{182D38}
\definecolor{grayline}{HTML}{AABCC0}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={The Continuum over a Fixed Canonical Model},
  pdfsubject={Set theory, forcing, determinacy and formal verification},pdfauthor={Serafim Batzoglou},
  pdfkeywords={determinacy, ordinal definability, canonical models, Vopenka cardinal, Ultrapower Axiom, continuum hypothesis}}
\setlist{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection.}}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{15pt plus 4pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 1pt}{4pt}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{grayline}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}\renewcommand{\headrulewidth}{0pt}}
\newtheoremstyle{statement}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\DC}{\mathsf{DC}}

\newcommand{\AD}{\mathsf{AD}}
\newcommand{\OD}{\mathrm{OD}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\Ord}{\mathrm{Ord}}

\newcommand{\VP}{Vop\v enka}

\newcommand{\forces}{\Vdash}
\newcommand{\res}{\mathbin{\upharpoonright}}

\newcommand{\pow}{\mathcal P}
\newcommand{\ct}[1]{\mathcal P_{\omega_1}(#1)}
\newcommand{\seq}[1]{\langle #1\rangle}

\newcommand{\Nexp}{\mathcal N}

\newcommand{\ck}[1]{\check{#1}}

\newcommand{\ccol}[1]{\operatorname{Col}(\omega,{<}#1)}
\newcommand{\scol}[1]{\operatorname{Col}(\omega,#1)}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\ran}{ran}

\DeclareMathOperator{\crit}{crit}

\DeclareMathOperator{\pr}{p}
\newcommand{\sect}[1]{\S\ref{#1}}

\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\cor}[1]{Corollary~\ref{#1}}
\newcommand{\phead}[1]{\par\Needspace{3.8\baselineskip}\addvspace{7pt}\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}

\newcommand{\ODD}{\mathsf{D}_{\mathrm{OD}}}

\title{The Continuum over a Fixed Canonical Model}
\author{Serafim Batzoglou}
\date{}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\rightmargin}{1.5em}}\item\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\newcommand{\TA}{\mathsf{TA}}
\newcommand{\UA}{\mathsf{UA}_{\rm ord}}
\newcommand{\quasi}{\mathcal Q}

\newcommand{\Ket}{<_{\mathrm k}}

\usepackage{tikz}
\newcommand{\PFA}{\mathsf{PFA}^{++}}
\newcommand{\MM}{\mathsf{MM}^{++}}
\newcommand{\Pmax}{\mathbb P_{\mathrm{max}}}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Fib}{\mathcal F}
\newcommand{\Ber}{\mathcal N}
\newcommand{\RR}{\mathbb R}

\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\small\color{accent}\textsc{Set theory}\hfill 2 January 2027}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{.75pt}}\par
\vspace{10pt}
{\centering\fontsize{20.6}{24.5}\selectfont\bfseries\color{ink}
The Continuum over a Fixed Canonical Model\par}
\vspace{8pt}
{\centering\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\vspace{3pt}
{\centering\small Proofs, formalization and text by OpenAI Codex\enspace
\hyperref[provenance]{(contributions and sources)}\par}
\vspace{5pt}
\begin{abstract}
From a \VP\ cardinal we obtain countable transitive models
\(M,W,C\) of \(\ZFC\) with the same reals but continua
\(\aleph_1,\aleph_2,\aleph_1\), respectively.
They share the expanded canonical model of the Berkeley Inner
Model Theory Group~\cite{BIMT}, with domain \(D\).
We construct \(W\) over the same \(D\) used to build the earlier
model \(M\) of the continuum hypothesis (CH)~\cite[\S\S11--17]{V3}. Neither model contains
the other, and \(M\cap W=D\).
The companion theorem~\cite[Theorem~23.1]{V3} gives \(C\) by
forcing CH over \(W\) without adding reals.
All three agree on countable sequences of ordinals and on the
sets hereditarily definable from ordinals.
For games of length \(\omega\) on any nonzero ordinal they have
the same ordinal-definable payoffs. For each such payoff the
same player wins in all three, possibly by different strategies.
Both assertions allow any one common \(\omega\)-sequence of ordinals
as a parameter.
Yet in one definable game on \(\omega_1\) no winning strategy
is common to \(M\) and \(W\). Every length-\(\omega\) game in \(W\)
on any nonempty set retains its outcome in \(C\), including indeterminacy.
Under arbitrary set forcing over each world we preserve first-order
truth in the expanded canonical model by transporting parameters
in transitive sets that \(D\) can enumerate by reals.
Three proof checkers, Lean, Nanoda and Doppio, accepted the
Lean~4 proof of the joint three-world theorem (\sect{verification}).
\end{abstract}

\section{Introduction}

How many real numbers are there if we have already agreed on all the real numbers?
Represent a real by an infinite binary sequence. The continuum
hypothesis (CH) says that a table with one row for each countable
ordinal can list all the reals. The number of rows is \(\aleph_1\),
the first uncountable cardinal. Any countably many rows with their
indices can be coded by a real. To record the whole table, mark
the ones in \(\omega_1\times\omega\), a set of size \(\aleph_1\).
Two universes can share every possible countable piece yet disagree
about the existence of a table covering all the reals.

Start with continuum \(\aleph_2\), the next cardinal after
\(\aleph_1\). Approximate a table by filling countably many rows.
A requirement is \emph{dense} if any approximation can be extended
to meet it. Forcing meets every dense requirement of the starting
universe. Each old real fits in a fresh row, so all appear. Why
are there no new reals? A \emph{name} for a real is a rule in the starting universe
describing a real in the extension. Before forcing, refine any
approximation to decide the digits of the named real in turn. The union is still countable, so
deciding the entire real is itself a dense requirement.

Now let two players alternately name countable ordinals forever.
A set of plays, the \emph{payoff}, specifies when the first player
wins. A real can code a countable ordinal by recording a wellordering
of a subset of the integers. A sequence of such codes fits into
one real. Thus the universes agree on the possible plays. But
a strategy must prescribe a move at every relevant finite history.
Even the first replies form an uncountable table. Which player
can guarantee victory against every response? The enumeration
argument alone tells us neither whether the definable payoffs
stay the same nor whether each has a winner.

We build \(W\) with the larger continuum and \emph{exactly} the
canonical inner model \(D\) of an earlier CH universe \(M\).
Their intersection is \(D\). An extension \(C\) of \(W\) restores CH.
On each nonzero ordinal all three have the same ordinal-definable
payoffs and the same winner for each. Can the winner play the same
way? Below a fixed countable ordinal all strategies are shared.
On \(\omega_1\) the second player can win in all three yet have
no winning strategy common to \(M\) and \(W\).

How can \(D\) tell us who wins if it cannot even wellorder the
reals? In \(D\) one player has winning instructions with a referee.
At each turn the player may specify a nonempty set and must succeed
whichever member the referee returns. Our worlds can choose differently.
The construction ensures that every countable sequence of objects of
\(D\) in any of them belongs to \(D\). Thus \(D\) sees each play,
including the referee's answers.

\clearpage
\subsection{Two comparisons with the same middle term}\label{maincomparison}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={text=ink,font=\small},
 base/.style={draw=accent,rounded corners=2pt,align=center,inner sep=6pt},
 arr/.style={->,>=stealth,thick,draw=accent}]
\node[base,minimum width=4.25cm] (d) at (0,0) {\(\boldsymbol{D}=M\cap W\)\\common canonical model};
\node[base,minimum width=4.25cm] (m) at (-4.5,2.2) {\(\boldsymbol M=D[G]\)\\\(\mathfrak c=\aleph_1\)};
\node[base,minimum width=3.75cm] (e) at (4,2.2) {\(E=D[g]\)\\\(\mathfrak c=\aleph_2\)};
\node[base,minimum width=3.75cm] (w) at (4,4.55) {\(\boldsymbol W=E[H]\)\\\(\mathfrak c=\aleph_2\), \((*)\), \(\PFA\)};
\node[base,minimum width=4.25cm] (c) at (-4.5,4.55) {\(\boldsymbol C=W[J][L]\)\\\(\mathfrak c=\aleph_1\)};
\draw[arr] (d.west) -| node[pos=.73,left,align=center]{restoration\\\(\omega_1\) rows} (m.south);
\draw[arr] (d.east) -| node[pos=.72,right]{\(\Pmax\)} (e.south);
\draw[arr] (e) -- node[right,align=center]{restoration\\\(\omega_2\) rows} (w);
\draw[arr] (w) -- node[above]{set forcing} node[below]{no new reals} (c);
\end{tikzpicture}
\end{center}
\noindent\textbf{Figure 1.} Arrows point to extensions. A restoration is a
union of bounded forcing extensions. Its label gives the number of
rows in the first collapse. Throughout, \(\Pmax\) and \((*)\)
use the full-\(\ZFC\) presentation of \sect{order}. The top arrow first
adds a listing of the reals, then makes \(W\) definable in \(C\) from
ordinals. The models \(M,W\) are incomparable. No arrow between \(C\)
and \(M\) is intended.

\medskip
The \emph{canonical model} \(\Nexp^X\) of the Berkeley Inner Model
Theory Group~\cite{BIMT} is built inside a universe \(X\) from
distinguished sets of ordinals and a predicate recording which
families of countable sets contain a club. Equality below includes
that predicate on the common domain. Write \(N^X\) for the domain.
The class \(\HOD^X\) consists of the sets hereditarily definable
from ordinals in \(X\).

Each model is countable from the outside. Inside it, an enumeration
counts only if the model contains it. All games last \(\omega\)
moves, and countable sequences are internal \(\omega\)-lists.

\begin{mainthm}[The three worlds]\label{main}
Assume \(\ZFC\) and a \VP\ cardinal. There are countable transitive
models \(M,W,C\) of \(\ZFC\), each with unboundedly many extendibles,
with the following properties.
\begin{enumerate}
\item They have the same ordinals, reals and countable sequences
of ordinals. Writing \(\kappa\) for their common \(\omega_1\) and
\(\gamma=\omega_2^W\), we have
\[
 \mathfrak c^M=\kappa,\qquad \mathfrak c^W=\gamma,\qquad \mathfrak c^C=\kappa .
\]
\item \(\Nexp^M=\Nexp^W=\Nexp^C\), with domain \(D=M\cap W\).
Moreover \(\HOD^M=\HOD^W=\HOD^C=\HOD^D\).
Neither \(M\) nor \(W\) contains the other. We have \(W\subsetneq C\).
The model \(C\) is a set-forcing extension of \(W\), and \(W\)
is definable in \(C\) from ordinals.
\item For every nonempty \(X\in D\), the four models have the same
plays on \(X\) and the same ordinal-definable payoffs.
This remains true with any one fixed \(x\in D\) allowed as a parameter,
in particular with any individual countable ordinal sequence of
any of the three worlds. Every payoff in \(D\) on \(X\) is determined
in all three outer worlds, with the same winning side.
\item For \emph{every} nonempty \(X\in W\) and payoff in \(W\) on
\(X\), the winning assertion for each player agrees between \(W\)
and \(C\). Some such games on \(\omega\) are undetermined in both.
\end{enumerate}
\end{mainthm}

\noindent A real can code a sequence of countable ordinals. Part (i)
goes further. The three worlds agree even on countable sequences
of arbitrarily large ordinals.

In \(C\) the ordinal \(\gamma\) still exists, but its cardinality
is now \(\kappa\). Compose \(W\)'s bijection from \(\gamma\) onto
the reals with \(C\)'s bijection from the reals onto \(\kappa\).

\Needspace{9\baselineskip}
\begin{corollary}[A common winner without a common strategy]\label{strategy}
I opens with a countable ordinal \(\alpha\). II wins if and only
if her replies list exactly the ordinals \(\leq\alpha\).
Repetitions are allowed and I's later moves are ignored.

This game on \(\omega_1\) has the same parameter-free definition
in \(D,M,W,C\). In \(D\), II wins with a referee in the sense of \sect{insided}, but neither
player has an ordinary winning strategy. In \(M,W,C\), II has
an ordinary winning strategy. One strategy in \(W\) wins in every
companion \(C\) of \sect{selected}. No winning strategy in either
\(M\) or \(W\) belongs to the other.

On every smaller nonzero ordinal, \(D,M,W,C\) have the same
ordinary strategies. For each payoff common to all four models,
equivalently each payoff in \(D\), one strategy wins in all four.
\end{corollary}

\Needspace{8\baselineskip}
\begin{proof}
All four models have the same \(\omega_1\) and the same plays,
so the stated rule defines the same payoff in each.
In \(D\), each opening admits a list \(\omega\twoheadrightarrow
\alpha+1\). Thus I has no winning strategy. Once a strategy fixes
the opening, any such list defeats it. On her first turn II can
ask the referee for one such list and then read it out, one entry
per turn. In \(M,W,C\), choice supplies lists for \emph{all}
openings at once. A strategy so obtained in \(W\) wins in every
selected \(C\), since none adds plays.

Suppose II had an ordinary winning strategy in \(D\). Work there.
For each countable \(s\subseteq\kappa=\omega_1\), let \(b_n(s)\)
be her \(n\)-th reply when I opens with \(\sup s\) and thereafter
plays zero. The opening is below \(\kappa\), since \(s\) is
countable also in \(M\). The replies must include every member of \(s\).

By Theorem~B(iv) there is a countably complete fine ultrafilter
\(U\) on the countable subsets of \(\kappa\) in \(D\). Think of
\(U\) as a countably additive zero-one probability law. Fineness
says that each fixed \(\xi<\kappa\) belongs to the sample almost
surely. The exceptional null set may depend on \(\xi\).
Whenever \(\xi\in s\), one of the replies must be \(\xi\).
\[
 \{s:\xi\in s\}\in U,\qquad
 \{s:\xi\in s\}\subseteq\bigcup_{n<\omega}\{s:b_n(s)=\xi\}.
\]
Some set in the union belongs to \(U\), since otherwise the
intersection of their complements would belong to \(U\).
Assign to \(\xi\) the least such \(n\). Distinct \(\xi\)'s give
distinct indices, since the corresponding sets for a fixed \(n\)
are disjoint. This injects \(\kappa\) into \(\omega\), a contradiction.

A winning strategy in \(M\) or \(W\) belonging to the other
would lie in \(D=M\cap W\) and win there on the same plays.

Finally, on a countable ordinal the graph of any strategy is
countable. An enumeration of its finite histories and moves
can be coded by one ordinal sequence. By Theorem~A(i) every such
strategy is shared, hence belongs to \(D\). For a common payoff
take a winning strategy in \(M\) by Theorem~A(iii). The same
strategy wins in all four.
\end{proof}

\phead{Comparing payoff sets}
Write \(\OD^Z(x)\) for the sets definable in \(Z\) from
ordinals and \(x\). For \(X\in D\) put \(\mathscr A_X=(X^\omega)^D\)
and set
\[
 \mathscr G_Z(X;x)=
 \{A\in Z:A\subseteq\mathscr A_X,\ A\in\OD^Z(x)\}.
\]
Omit the parameter for ordinary \(\OD\). For each fixed \(x\in D\), Theorem~A(iii) gives
\begin{equation}\label{equation}
 \mathscr G_M(X;x)=\mathscr G_D(X;x)=\mathscr G_W(X;x)=\mathscr G_C(X;x).
\end{equation}
The alphabet restricts which sets we count. It need not be allowed
in the definition. A formula saying \emph{CH and the first move
is zero} defines, on the binary alphabet, the empty payoff
in \(W\) and a winning payoff for player I in \(M\) and \(C\).
Both sets are definable everywhere. We follow the \emph{set} across worlds.

\phead{The independence assertion}
Write \(\ODD\) for determinacy of all ordinal-definable payoffs
on all nonzero ordinals. Relative to our hypothesis, CH remains
undecided over \(\ZFC\) even with \(\ODD\) strengthened to allow
any one countable ordinal sequence as a parameter, unboundedly
many extendibles and the remaining conclusions of Theorem~B.
Indeed, \(M\) and \(W\) satisfy these assertions and give opposite
answers to CH. Theorem~A also identifies their canonical models
and compares individual games.

\subsection{What was known and what changes here}

Taranovsky~\cite{Tar} asked about determinacy with a referee and
proposed using homogeneous forcing to recover ordinary winning
strategies in the presence of choice. We consider games of length
\(\omega\). The Berkeley Inner Model Theory Group introduced the
canonical model, proved invariance of its expanded theory under set
forcing and established determinacy there for games with real moves
\cite[Definition~2.2, Theorem~2.5 and Corollary~2.11]{BIMT}.
Their companion paper develops the referee formalism and gives
a conditional transfer theorem for a given alphabet
\cite[\S\S1--3]{DetCon}.

The particular model \(D\) used here, its referee strategies on
all nonempty alphabets and its restoration \(M\) come from
\cite[Proposition~16.3, \S\S11--17]{V3}. That paper calls the
restoration \(W\). Its first collapse gives CH~\cite[\S23.4]{V3}.

Why build a second restoration? The earlier companion construction
already changes the continuum without changing the canonical model
of its starting world. But in the example of
\cite[Corollaries~23.3 and 24.4]{V3}, the preceding step of adding
Cohen reals had changed the original canonical model. Some
ordinal-definable payoffs outside the new canonical model had no
winner, and the companion preserved those failures. The question
on p.~87 of~\cite{V3} asks for the larger continuum \emph{with}
\(\ODD\).

The world \(W\) answers this question affirmatively and has the
very same canonical model as \(M\). To build \(W\) we start again at \(D\).
We use the full-\(\ZFC\) presentation of Woodin's
\(\Pmax\)~\cite{Woodin} specified in \sect{order}.
It gives us a model where the continuum is already \(\aleph_2\).
A first collapse with \(\omega_1\) rows would immediately list
the reals and restore CH. We therefore begin the restoration with
\(\omega_2\) rows. Two issues arise. The ground \(D\)
cannot wellorder its reals. In \(E=D[g]\) we can wellorder them,
but the longer construction requires \(\DC_{\omega_1}\), the
ability to make \(\omega_1\) successive dependent choices from
arbitrary sets in \(E\). And once choice
has been restored we must identify the canonical model
\emph{literally}. Invariance of its theory alone cannot say that
a particular payoff is still there. Sections~\ref{start}--\ref{mixed}
address these issues. We then compare the outcomes on this pair
and apply the earlier companion to its non-CH member.

\phead{Two further tests}
The first concerns forcing axioms. We arrange Woodin's \((*)\)
in the presentation of \sect{order} and the double-plus proper
forcing axiom in \(W\). Neither CH world satisfies this \((*)\).
The second concerns measures. The same inner model compares all
measures on each ordinal, whereas each outer world has large
families of incomparable measures. The earlier companion theorem
\cite[Theorem~23.4]{V3} preserves the size of a family of normal
measures on \(\rho\) specified by trace and Mitchell rank when
its old size is at least \(\rho\). We show that in \(W\) every
nonempty such family has size at least \(2^\rho\). Thus the
theorem applies to all of them on the way from \(W\) to \(C\).

\phead{When forcing adds reals}
If a new real is a new play, how should an old payoff judge it?
For extensions of the first restoration, \cite[\S24]{V3}
already interprets individual canonical binary payoffs by trees.
We use its complementing trees~\cite[Theorem~C(i)]{V3} for
hereditarily countable alphabets. Theorem~E assembles the resulting
interpretations into one map in each extension of \(M,W\) or \(C\).
It transports parameters belonging to transitive sets that \(D\)
can list by reals, and preserves truth of formulas whose quantifiers
range over the whole expanded model.

\phead{How to read the proofs}
For the games, start with \sect{descent} and \sect{thirdgames},
taking the construction in \S\S\ref{start}--\ref{mixed} for granted.
For the construction, the key steps are the choice argument
in \sect{choice} and the intersection and club comparison in
\sect{mixed}. Section~\ref{selected} builds \(C\) over \(W\).
Section~\ref{transfer} proves the additional forcing axioms.
We return to the enumeration in \sect{boundary} and prove the
parameter theorem in \sect{absolute}.

\section{The simultaneous conclusions}\label{statements}

All assertions in this section refer to the witnesses of Theorem~A.
We call the three universes \emph{exteriors} of \(D\).
No further selection of an exterior is implicit. We write
\(\ct X=[X]^{\le\omega}\), including the empty set. A club on this
space is cofinal under inclusion and closed under increasing
\(\omega\)-unions. Stationary sets meet every club. In a universe
with choice we use interchangeably the club filter generated by
closure under countably many finitary operations.

\subsection{Inside and outside the common model}\label{insided}

A referee strategy allows its player to specify a nonempty set
before each move, receive an arbitrary member and then play.
Instructions may remember all answers and must win for every
sequence of answers. Taranovsky's axiom \(\TA\) asserts that for
every game on a nonempty set one of the two players has a winning
referee strategy~\cite{Tar}. For the formulation by states and
the choice problem below see~\cite[\S\S1--2]{DetCon}.

For example, fix a nonempty set \(Y\). At each round I presents
a nonempty subset of \(Y\) and II must return one of its members.
The first illegal move loses, and II wins if play continues forever.
One may use the disjoint union of the two move sets as alphabet.
With a referee, II simply passes on each request and plays the
answer. An ordinary winning strategy for II would already give
a choice function on all nonempty subsets of \(Y\) by its first
responses.

A \emph{measure} here is a countably complete ultrafilter.
Equivalently, it assigns probability zero or one to every subset
of its domain, countably additively. We identify it with the family
of sets of probability one. Following \cite[\S2]{V3}, we say
that measures \(U,V\) on \(I,J\) admit an \emph{internal
comparison} if there are families of measures
\(V_i\) on \(J\) and \(U_j\) on \(I\) such that for every
\(B\subseteq I\times J\),
\[
 \{i:B_i\in V_i\}\in U\quad\Longleftrightarrow\quad
 \{j:B^j\in U_j\}\in V .
\]
Here \(B_i,B^j\) are the row and column sections. Thus one joint
law can be computed by conditioning in either direction.
The Ultrapower Axiom on ordinals, \(\UA\), requires comparison
for measures on the same ordinal. We use the orders of
\cite[\S\S2--6]{V3}. In particular \(U\Ket V\) on an ordinal
means \(U\) is a \(V\)-average of measures concentrating below
the index almost everywhere.

For normal measures \(U,V\) on a cardinal \(\rho\), the Mitchell
relation \(U\triangleleft V\) in a \(\ZFC\) exterior means that
\(U\) belongs to the transitive collapse of the ultrapower by \(V\).
In \(D\) we use Goldberg's formulation without choice
\cite[\S3.3]{Gold}, as in~\cite[\S4, Proposition~4.7]{V3}. In the uncollapsed ultrapower
of \(D\) by \(V\) there must be a single point whose members are
exactly the classes
\[
             [i\mapsto A\cap i]_V \qquad (A\in U).
\]
All representatives are functions in \(D\). We do not require
the ultrapower to regard that point as a measure.
Write \(o_Z(U)\) for the rank in this order in \(Z\), starting
at zero.

For the original pair \(D,M\) see \cite[Corollary~11.5, Proposition~16.3
and \S17]{V3} for games and identification, and
\cite[Theorems~D, 3.3, F and G]{V3} for comparison and measures.

\begin{mainthm}[The five conclusions for each exterior]\label{five}
For each \(Z\in\{M,W,C\}\) the pair \(D,Z\) satisfies the following.
\begin{enumerate}
\item \(Z\models\ZFC\) with a proper class of extendibles and
determinacy on each nonzero ordinal for payoffs definable from
ordinals and any fixed countable ordinal sequence.
\item \(D=N^Z\models\ZF+\DC+\TA\) with a proper class of extendibles.
It contains all the payoffs in (i) and all countable \(Z\)-sequences
of its elements. For every game in \(D\) on a nonempty set, winning
with a referee in \(D\) and winning ordinarily in \(Z\) are equivalent
for each player.
\item In \(D\), \(\UA\) holds. The Ketonen order wellorders the
measures on each ordinal. The Mitchell order wellorders the normal
measures on each cardinal.
\item In \(D\), each \(\ct X\) carries a unique fine diagonally
normal measure \(\quasi_X\). There is a strictly increasing,
unbounded sequence of ordinals \(\seq{\lambda_\xi:\xi\in\Ord}\),
definable in \(D\) from finitely many parameters in \(D\),
such that whenever \(\xi<\eta\), intersection with \(\lambda_\xi\)
projects \(\quasi_{\lambda_\eta}\) to \(\quasi_{\lambda_\xi}\),
yet these two measures admit no internal comparison.
\item In \(Z\), \(\UA\) fails. For every measurable \(\rho\)
of \(Z\) each normal measure \(U\) on \(\rho\) has a trace
\(\Tr_D(U)=U\cap\pow(\rho)^D\) belonging to \(D\) and normal there.
Every nonempty family
\begin{equation}\label{fiber}
 \Fib_Z(\rho,T,a)=
 \{U: U\text{ normal on }\rho\text{ in }Z,\ 
             \Tr_D(U)=T,\ o_Z(U)=a\}
\end{equation}
has size at least \((2^\rho)^Z\) in \(Z\). It is a Mitchell
antichain and its distinct members admit no internal comparison in \(Z\).
\end{enumerate}
\end{mainthm}

Measures in one family \eqref{fiber} assign identical probabilities
to every subset of \(\rho\) belonging to \(D\). Two distinct
members must therefore differ on an event outside \(D\).

Fineness means that almost every sample contains any one prescribed
element. Diagonal normality means that given a measure-one requirement
for each \(x\in X\), almost every sample \(s\) meets the requirements
indexed by \(x\in s\). Normal measures on ordinals contain all strict
tails and have the corresponding diagonal property with indices below
the current ordinal. The distinction between (iii) and (iv) matters
in the absence of choice. A space of countable subsets of an ordinal
need not be wellorderable.

The companion theorem~\cite[Theorem~23.4]{V3} preserves the
size of a realized family provided its size in the starting
world is at least \(\rho\). By Theorem~B(v) in \(W\), every
realized family meets this threshold. We make the choices in the
construction explicit so that the conclusion holds for each of them.

\begin{mainthm}[Following the full family]\label{following}
Take the two-step extension of \sect{selected}, using the first
strongly inaccessible above the bound specified there for the
second forcing. For every such choice over our \(W\), the conclusions
of Theorems~A and B hold with the resulting \(C\), and the
measurable cardinals of \(W,C\) coincide. At each such \(\rho\)
the map
\[
 U\longmapsto U^+=
 \{B\in\pow(\rho)^C:(\exists A\in U)\ A\subseteq B\}
\]
is a bijection in \(C\) from the old normal measures onto all the
new world's normal measures. Each \(U^+\) is the unique normal
extension of \(U\). This map preserves and reflects the Mitchell
order, preserves ranks and traces on \(D\), and restricts to a
bijection between the two families in \eqref{fiber} for each
\(T,a\). They are nonempty simultaneously. In that case there
are common ordinals \(\nu,\xi\) such that
\[
 (2^\rho)^W=\nu=(2^\rho)^C,\qquad
 |\Fib_W(\rho,T,a)|^W=\xi=|\Fib_C(\rho,T,a)|^C,\qquad
 \rho\le\nu\le\xi .
\]
\end{mainthm}
A bijection in \(C\) by itself would leave open the possibility that
the old cardinal had collapsed. The last assertion rules that out.
We make no such identification of ranks between \(M\) and \(W\).

\subsection{The forcing assertions}

A forcing axiom asks how often a collection of requirements that
can be met by adjoining a generic filter can already be met inside
the universe. The double plus requires the solution also to preserve
specified witnesses of stationarity. Use nonempty set preorders,
stronger conditions smaller. In a
\(\ZFC\) world with \(\lambda=\omega_1\), SSP means preserving
\(\lambda\) as first uncountable and preserving stationary subsets
of \(\lambda\). Properness means preserving stationary families on
\(\ct X\) for every old \(X\). Countable distributivity means that
every generic extension has only old \(\omega\)-sequences on every
old alphabet. Properness preserves each old stationary family.
Countable distributivity leaves the whole space of countable
subsets unchanged. Either suffices to keep the entire old space
stationary, the condition in Theorem~D(i).

For an SSP order \(P\) we use the following table form of
\cite[\S2, Definition~2.1]{AS}. Take dense sets \(D_i\) and tables
\(F_i\subseteq\lambda\times P\) for \(i<\lambda\) whose readings
\[
 F_i[h]=\{\alpha<\lambda:(\exists p\in h)\,(\alpha,p)\in F_i\}
\]
are stationary for every generic \(h\). The axiom asks for a filter in
the world meeting every \(D_i\) with all readings stationary there.

A stationary-set name gives the table of all positive forcing
decisions. Conversely, regard each table as a name by replacing
indices with their check names. For a generic filter the two
readings agree by the truth lemma. For the filter supplied by
the axiom there is one more step. For each \(i,\alpha<\lambda\)
let \(S=\{p:(\alpha,p)\in F_i\}\). Ask the filter to meet
\[
 \{q:(\exists p\in S)\ q\le p\}
 \ \cup\ \{q:(\forall p\in S)\ q\perp p\}.
\]
This set is dense by taking a common refinement whenever possible.
There are only \(\lambda\) additional requests. If a filter member
forces \(\alpha\) into the name, directedness rules out the
second alternative, since such a condition forces nonmembership.
Upward closure then puts a member of \(S\) in the filter.
Thus every positive bit read by forcing decisions is actually
witnessed in the table.

\begin{mainthm}[The larger continuum]\label{axioms}
For the full-\(\ZFC\) presentation of \sect{order}, the same
\(g\) witnesses Woodin's \((*)\) in \(E\) and \(W\) in Figure~1.
This version of \((*)\) fails
in \(M,C\). In \(W\) the following assertions hold together.
\begin{enumerate}
\item The double-plus assertion holds for all proper orders
\((\PFA)\) and all countably distributive SSP orders, without
a size bound. More generally it holds for SSP orders forcing
stationarity of the old countable subsets of each old set.
\item Every SSP order is semiproper, in the precise sense of
\sect{semi}, and the nonstationary ideal \(\NS_\kappa\)
is saturated. Thus every family of stationary subsets of \(\kappa\)
with pairwise nonstationary intersections has size at most \(\kappa\).
\item Suppose \(\kappa\subseteq X\) and \(T\subseteq\ct X\) is
projectively stationary, meaning that for each stationary
\(S\subseteq\kappa\), stationarily many \(a\in T\) have
\(a\cap\kappa\in S\). Given stationary \(T_i\subseteq T\)
on \(\ct X\) for \(i<\kappa\), a club \(B\) there and a partial
function \(f:X\times[X\times X]^{<\omega}\rightharpoonup X\),
there is a continuous increasing chain \((a_\alpha:\alpha<\kappa)\)
in \(T\cap B\). The traces \(a_\alpha\cap\kappa\) are strictly
increasing ordinals. Each \(a_\alpha\) and their union \(Y\)
are closed under \(f\). We have \(\kappa\subseteq Y\subseteq X\),
\(|Y|=\kappa\), and the range is club on \(\ct Y\). For each \(i\),
both the positions of visits to \(T_i\) and the traces at those
visits are stationary in \(\kappa\). The visiting samples are
stationary on \(\ct Y\).
\end{enumerate}
\end{mainthm}
In particular, taking \(T=\ct X\) and repeating a single stationary
set gives weak reflection. Taking all \(T_i=T\) gives a club
inside the projectively stationary set on a smaller support.

The contrast with the CH worlds is already visible for finite
binary strings ordered by extension. This countable forcing is
proper. If CH holds, one can ask a filter to reach every finite
length and to disagree with each real somewhere, using only
\(\omega_1\) dense requests. Its union would be a real different
from every real in the universe. Thus neither CH world satisfies
even the ordinary proper forcing axiom.

\phead{Scope}
Full \(\MM\) enters in an auxiliary universe. We leave open here
the double-plus assertion at \(W\) for arbitrary SSP orders of size
at most \(\mathfrak c\), even though our two positive classes have
no size restriction. The qualification concerns this particular \(W\).
Blue, Larson and Sargsyan~\cite[Theorem~2.9]{BLS} obtain \(\MM(\mathfrak c)\)
by forcing over Nairian models. We make no strengthening concerning
Chang models.

\subsection{Parameters through arbitrary forcing}\label{parameters}

Theorem~A compares fixed sets in three universes. Now start in
any one of them and force, possibly adding reals. The Berkeley
invariance theorem gives agreement on \emph{sentences} for arbitrary
set forcing and an elementary embedding after further forcing
in the specified collapse comparison~\cite[Theorem~2.5]{BIMT}.
For extensions of the earlier restoration,
\cite[\S24, Theorem~24.1]{V3} also interprets individual canonical
binary payoffs by complementing trees. Which objects can we name
in a single comparison that works in each extension? If we name the set of all reals,
its image must include any new reals, even though every old real
is fixed.

Write \(\mathcal B=\omega^\omega\) for Baire space. In a transitive
model \(J\) of \(\ZF\) we use the domain
\[
 \mathcal H(J)=
 \{x\in J:\exists T\in J\ \exists f\in J\
   (x\in T,\ T\text{ transitive},\ f:\mathcal B^J\twoheadrightarrow T)\}.
\]
Transitivity says that every member of a listed object is also on
the list. The list may repeat entries. For instance, if \(A\) is
a set of reals in \(J\), take all reals as entries, whether
or not they belong to \(A\), and include \(A\) itself as one
more entry. With reals viewed as subsets of \(\omega\), adjoining
the natural numbers suffices for transitivity. The list lives
in \(J\) and uses no wellordering of the reals.

\Needspace{22\baselineskip}
\begin{mainthm}[Generic absoluteness with parameters]\label{transport}
Let \(B\) be any of \(M,W,C\). For every set-forcing extension
\(Y\) of \(B\) there is an injection
\[
       e_{B,Y}:\mathcal H(D)\longrightarrow\mathcal H(N^Y).
\]
The domain is a set in \(D\), and the entire graph belongs to \(Y\).
The maps have the following properties.
\begin{enumerate}
\item For every finite tuple \(\vec x\) from \(\mathcal H(D)\)
and every formula \(\varphi\) in the language of membership with
the Berkeley predicate,
\[
 \Ber^B\models\varphi(\vec x)
 \quad\Longleftrightarrow\quad
 \Ber^Y\models\varphi(e_{B,Y}(\vec x)).
\]
The quantifiers range over the full canonical models.
\item Every hereditarily countable set of \(B\) belongs to the domain and is fixed.
For every nonempty hereditarily countable alphabet \(X\) of \(B\)
and every payoff \(A\in D\) on \(X\), we have \(A\in\mathcal H(D)\).
There is a complementing pair of trees in \(B\) for \(A\)
covering \(Y\). Every such pair interprets \(A\) in \(Y\)
as the same payoff \(e_{B,Y}(A)\) on \(X\).
In particular,
\[
             e_{B,Y}(A)\cap (X^\omega)^B=A.
\]
\item The map for the trivial extension is the identity. For a
further set-forcing extension \(Z\) of \(Y\),
\(e_{B,Z}=e_{Y,Z}\circ e_{B,Y}\), where the same construction
over \(Y\) starts with \(\mathcal H(N^Y)\).
\end{enumerate}
\end{mainthm}

Section~\ref{absolute} proves the theorem for every countable
transitive \(B\models\ZFC\) with unboundedly many extendibles,
taking \(D=N^B\). In particular it applies to every companion
selected in \sect{selected}. Only the free parameters are
restricted in (i).
Take \(X=\omega\) and the payoff consisting of all plays.
Then \(e_{B,Y}(\mathcal B^B)=\mathcal B^Y\) by (i), even if
\(Y\) adds reals. Each old stream is fixed by (ii).
For a general payoff in (ii), a complementing pair supplies
separate witnesses for membership and nonmembership
(\sect{trees}). Every old ordinary winning strategy for such a
payoff still wins for its image, even against new plays
(\sect{newplays}). When \(B=M\) or \(W\), \lem{comparisonfacts}(ii)
gives a map on all of \(D\) under an additional sample preservation
hypothesis. We make no identification of the two maps on their
common domain.

The CH example in \sect{maincomparison} concerns formulas evaluated
in the \emph{outer} universes. In (i) we evaluate the formulas
inside their \emph{canonical} models.

\section{The starting point and the leading forcing}\label{start}

\subsection{Ranks, samples and the Berkeley model}

We use the predicate formulation of a \VP\ cardinal
\cite[Definition~6 and Proposition~7]{BT}. The cardinal \(\Omega\)
is inaccessible. For each \(A\subseteq V_\Omega\) some cardinal
\(\delta<\Omega\) has, for every \(\delta<\eta<\Omega\), an
elementary embedding
\[
 j:(V_\eta,\in,A\cap V_\eta)\longrightarrow
 (V_\zeta,\in,A\cap V_\zeta),\qquad
 \zeta<\Omega,\quad \crit(j)=\delta,\quad j(\delta)>\eta .
\]
For extendibility in a world we use unexpanded ranks there, an
uncountable cardinal, every higher source rank, and an embedding
whose graph belongs to that world.

In a \(\ZFC\) exterior \(B\) with unbounded supercompacts, use
the ordinary countable stationary tower at a supercompact \(\delta\).
Write \(j:B\to R\) for the generic embedding, \(U\) for the
forcing extension and \(t_\delta\) for the action on ordinals.
For a support \(X\) of size below \(\delta\), the seed is \(j[X]\),
the set of pointwise images. It is countable in \(R\). The tower
sends \(\omega_1^B\) to \(\delta=\omega_1^U\). Its targets are closed
under countable sequences in \(U\). A test on countable samples
holds at the seed in all outcomes exactly when it contains a club.
Indeed a stationary set of failures on \(\eta<\delta\) is itself
a condition forcing failure. For a general support use a bijection
\(f:\eta\to X\). It transports clubs and \(j(f)[j[\eta]]=j[X]\).
Tests on several supports pull back to their union by intersection.

By the Berkeley invariance and representation theorems
\cite[2.3, 2.7, 2.13--2.15]{BIMT}, \(t_\delta\) is fixed
independently of the generic. A set \(S\) of ordinals is canonical
precisely when \(j(S)\) is likewise fixed. At any \(\eta\) the
canonical algebra is \(C_\eta=\pow(\eta)\cap N^B\), and
\[
 N^B=\bigcup_\eta L(C_\eta)[F_\eta],\qquad
 \Nexp^B=(N^B,\in,\vec F\cap N^B),
\]
where \(F_\eta\) is the exterior club filter on \(\ct{C_\eta}\)
and \(\vec F\) records pairs of indices and tests. Each
\(\alpha<t_\delta(\eta)\), \(0<\eta<\delta\), has a representative
\(j(f)(j[X])=\alpha\) in every outcome, on an ordinal support
below \(\delta\), with values below \(\eta\) by truncation.
We call such a representative fixed.

The expanded structures of \(R,U\) agree. After further forcing
they agree with the structure in a collapse extension by
\(\operatorname{Col}(\omega,{<}\delta)\). The expanded theory is
invariant under set forcing. Every nonempty canonical set is a
surjective image in the model of some \(C_\eta\), and all countable
lists of canonical elements belong to the model. The exterior club
filter restricts to a fine normal ultrafilter there
\cite[Proposition~2.4 and Theorems~2.3, 2.5, 2.8]{BIMT}.
By \cite[Theorem~2.10 and Corollary~2.11]{BIMT} the canonical sets
of reals are universally Baire and the model satisfies determinacy
for real moves. In particular a wellorderable set of reals there
is countable, by the perfect set property and the impossibility
of wellordering the reals under determinacy.

\subsection{Choosing the common ground once}\label{site}

Apply the construction of \cite[Theorem~11.1 and
\S\S12--17]{V3} in its countable presentation. It supplies the
terminal ground \(D\), the presenting exterior and the original
restoration \(M=D[G]\), with \(D=N^M\). Brackets for a restoration
mean the union over bounded prefixes. There are cofinally many
reflecting extendible cuts \(\delta\) in \(M\). Every object of
rank below such a cut occurs at a prefix whose order has rank below
the cut \cite[equation~(41)]{V3}. Two copies may be taken independently.
The ground satisfies \(\ZF+\DC+\TA\) with unbounded extendibles
and the conclusions of Theorem~B(iii),(iv)
\cite[Proposition~16.3, \S17 and Theorems~D, F]{V3}.
By \cite[Theorem~2.8]{BIMT} the trace of the exterior club filter
on each canonical support is itself an internal fine normal
ultrafilter. Uniqueness therefore identifies it with \(\quasi_X\).
First-order
assertions about the canonical structure transfer to that of any
set extension of \(M\). External assertions about ranks and
representatives will require separate arguments.

We need a common supply of cuts for two iterations, although only
the first has been specified. Here is the extra selection in the
rank construction of \cite[\S\S12,14]{V3}. We require cofinally
many \(a\) such that for arbitrarily large \(b\) there is an elementary map
\[
 k:V_b^D\longrightarrow V_d^D,\qquad
 \operatorname{crit}(k)=a,\quad k(a)=c,\quad a<b<c<d.
\]
The graph belongs to \(D\). All four heights reflect, and each
is itself the critical point of an auxiliary elementary map
between reflecting ranks. Each is also a limit of smaller
reflecting cuts with such maps. The auxiliary map at \(b\), for
example, will bound the ranks of names at the source of \(k\).

Make the selection before taking the countable hull. Mark a
height if it is the critical point of elementary rank maps with
cofinally high reflecting sources and reflecting targets. Every
critical point selected by the original construction, even with
an additional predicate and closure function, is marked. Indeed
one can take successively higher selected heights as sources.
Choose a function taking each ordinal to a larger marked height.
Repeat the construction with the marking predicate and closure
under this function. Choose \(b\) itself as a higher selected
critical point. Take the map at \(a\) on a domain extending past
\(b\) and then restrict it. Since the predicate applies also to
the code for \(b\), it transfers the marks at \(a,b\) to \(c,d\).
Closure under the function gives the smaller cuts at all four
heights. Include the function, both systems of maps and their
selection tables in one hull. Evaluating a table at a height in
the hull before collapse retains the entire corresponding graph
after collapse \cite[\texttt{RankSelector}, \texttt{RankPlan},
\texttt{PullClusters}, \texttt{ClusteredSite}]{Formal}.

For a set forcing over \(D\) retain the maps whose critical
points exceed the ranks of the forcing and its order relation.
They fix the forcing pointwise. Lift them and the elementary
inclusions with the same generic on both sides. At each reflecting
height, names for objects of lower rank can be taken below the
height by the rank bound for small forcing. Thus extending the
rank gives the corresponding rank of the extension
\cite[\texttt{RankAfter}]{Formal}. The lower auxiliary cuts
still form a cofinal family at each retained height. This gives
the \emph{same} critical points for the two definable recursions.

\subsection{The full-\texorpdfstring{\(\ZFC\)}{ZFC} presentation of Woodin's axiom}\label{order}

Woodin's forcing uses a countable model as an approximation.
A condition records a subset of that model's first uncountable
ordinal, called its mark. A stronger condition must explain how
the old approximation grows into the new one. The comparison
maps describe this growth.

We specify the order because its conditions occur as actual elements
in two different constructions. For the fragment and ideal
conventions in related presentations see
\cite[Definitions~2.2--2.3 and footnote~10]{AS} and
\cite[\S\S1--3]{Larson}. In a transitive \(\ZFC\) universe
a condition is \(((B,I),a)\), where
\begin{enumerate}
\item \(B\) is a hereditarily countable transitive model of full
\(\ZFC\). With \(k=\omega_1^B\), it satisfies Martin's axiom
for ccc preorders and \(k\) dense requests. In \(B\), \(I\) is a
normal uniform ideal on \(k\) and \(a\subseteq k\).
\item For some real \(x\in B\) the constructible section in \(B\)
with transitive base \(k\cup\{k,a,x\}\) computes \(k\) as first
uncountable.
\item The pair \((B,I)\) is generically iterable. At successors
take generic ultrapowers using the positive sets of the current
ideal and carry the ideal by the embedding. At limits take direct
limits. For every hereditarily countable coded run, at each recorded
stage every available positive-set generic gives a well-founded
successor, and at a nonzero limit there is no descending sequence
in the direct limit.
\end{enumerate}
A strict strengthening \(((B',I'),a')\) sees \(B\) hereditarily
countable and contains a correct iteration through \(k'=\omega_1^{B'}\)
with first-to-last map taking \(a\) to \(a'\). The last ideal is
\(I'\) restricted to the last model. Include equality in the order.
Using literal inclusion of positives gives the same generics as
inclusion modulo the ideal. One refines away a specified null set
by density, and applies this twice for a literal common refinement.

The defining tests are on hereditarily countable codes. Successor
codes tabulate equality and membership of functions modulo the
generic and the constant-function map. Limit codes tabulate the
coherent direct system. A descending sequence and the witnesses
to its successive comparisons are countable data. Well-founded
countable diagrams collapse absolutely. Thus the tests give the
same order in the common \(L(\RR)\) and the exteriors with these
reals. In a choiceless model we use the coded definition over
\(\HC\), with the order computed in \(L(\RR)\). We need no
identification with other choices of a fragment of \(\ZFC\).

Write \((*)\) in \(Z\) for the following assertion. For
\(\lambda=\omega_1^Z\) and \(R=L(\RR)^Z\), we have \(R\models\AD\)
for integer games, and some \(g\in Z\) is \(\Pmax^R\)-generic over
\(R\), with \(R[g]\subseteq Z\) a model of \(\ZF\) and
\[
                     \pow(\lambda)^{R[g]}=\pow(\lambda)^Z .
\]
We specify a witness even in the possibly choiceless intermediate world.

\subsection{The auxiliary extension}\label{auxiliary}

The next two sections compare two applications of the leading
forcing. Here is the plan, with each order computed in its own row.
\[
\begin{array}{rcll}
 J_0=N^V &\xrightarrow{\quad h\quad}& E_0=J_0[h]\subseteq V
      &\qquad\text{auxiliary construction},\\
 D=N^M &\xrightarrow{\quad g\quad}& E=D[g]\subseteq M[g]
      &\qquad\text{construction of Figure~1}.
\end{array}
\]
In the top row we can use Martin's Maximum in \(V\) to find \(h\)
and to prove that \(E_0\) has enough choice for the restoration.
In \sect{actualfilter} we express what we need as forcing statements
over \(J_0\). Generic invariance transfers these statements to \(D\).
There we choose a new filter \(g\) over \(M\).
The two filters need not be related.

For the full-\(\ZFC\) order of \sect{order} we use technical
lemmas from~\cite{Formal}. We give their hypotheses and explain
how the pointclass, the generic and the ambient universe enter.

\begin{proposition}\label{preparation}
There is a set extension \(V\) of \(M\) satisfying \(\MM\).
Put \(J_0=N^V\), \(\lambda=\omega_1^V\).
The order above is nonempty, countably closed and cone homogeneous
in the original and prepared presentations, with the cone maps
in their respective \(L(\RR)\)'s. Call \(b\subseteq\lambda\)
\emph{plain} if the recovery test (ii) holds at \(\lambda\)
in \(V\) with the empty real. For each plain \(b\), let \(h_b\)
consist of all conditions admitting a correct iteration through
\(\lambda\) to \(b\) with final ideal the trace of \(\NS_\lambda^V\).
Then \(h_b\in V\) is a filter generic over \(J_0\) and
\[
 \pow(\lambda)^V\subseteq L(\RR)^V[h_b].
\]
For at least one such \(b\), some condition in \(h_b\) itself
satisfies (ii) with the empty real. Use this \(h_b\) for \(h\).
\end{proposition}

\begin{proof}
The preparation uses the semiproper iteration for Martin's
Maximum~\cite{FMS,AS}. Use an extendible above the first uncountable
in \(M\). The iteration theorem and the inclusion theorem
of \cite[\texttt{PrepareExteriorIteration}, \texttt{Inclusion1033}]{Formal}
give a nonempty order forcing the double-plus assertion for
all SSP orders. After a scheduled semiproper factor one lists the
preceding order in length \(\omega_1\) and completes. The revised
limits preserve semiproperness of the quotients. The listing and
scheduling are used to reflect the dense and stationary-name tables.
Choose an actual generic by external countability. Higher extendibles
survive by lifting above the rank of the forcing. This preparation
is available over any of the rich exteriors used below, where rich
means countable transitive \(\ZFC\) with unbounded extendibles.

We specify the order results used in the application of the
Asper\'o--Schindler argument.
\begin{enumerate}
\item The order and joint iteration theorems
\cite[\texttt{RaiseIterable}, \texttt{ColumnSupply}]{Formal}
give the order properties in a rich exterior admitting a
preparation for Martin's axiom at \(\omega_1\) and saturation of
\(\NS_{\omega_1}\). Both follow from \(\MM\). Use the preceding
preparation for \(M\), and the trivial one for \(V\).
For closure pass to a cofinal strictly descending subsequence
unless the sequence stabilizes. Use a sufficiently high supercompact
rank of the prepared extension, with its nonstationary ideal \(I\).
The tower target in which we test the condition sees this rank as
countable. The full tower extension contains both the preparation
and the testing target and has the height of the preparation.
These are the hypotheses for iterability in the tester
\cite[\texttt{RaiseIterable}, \texttt{SiteTower},
\texttt{SiteCondition}]{Formal}. The rank contains the hereditarily
countable codes for the chain and the adjacent iteration graphs.
Joint comparison there gives maps \(j_n\) into transitive targets
with the rank's first uncountable, with image ideals the traces of
\(I\) and \(j_{n+1}\circ i_{n,n+1}=j_n\). Thus all marks have one
image. Lifting the adjacent comparisons gives a lower bound in the
tester, and reflection fixes the chain code. Compare
\cite[Lemma~3.4]{Larson} and \cite[\texttt{JointImages}]{Formal}.
The cone isomorphisms change the mark along internal iterations
of a common countable base \cite[Lemma~2.10]{Larson}. Their parameters
and witnessing iterations are hereditarily countable, so separation
over the common codes gives the maps already in the real model.
Closure descends there too, since a lower bound is hereditarily countable.
\item To obtain the distinguished member, first choose a plain
mark in a supercompact rank with the correct first uncountable,
coding countability witnesses for all smaller ordinals. These
witnesses persist in \(V\). Reflection gives a plain
\(b\), a condition satisfying (ii) with the empty real and
a correct iteration witnessing its membership in \(h_b\)
\cite[\texttt{Sim.ReflectPlain}, \texttt{Sim.SiteReflect}]{Formal}.

Now fix \emph{any} plain \(b\) in \(V\), keeping it fixed for
every dense set. Apply the dense-set assertion of the next
paragraph first to the whole order. The terminal model of the
resulting iteration is a transitive set computing \(\lambda\)
correctly and witnessing recovery of \(b\). This supplies the
starting model needed for the marked comparison and spanning
theorems \cite[\texttt{Sim.Started}, \texttt{SiteMarked},
\texttt{SpanningPower}, \texttt{MarkedHits}]{Formal}.
Correct comparisons compose. Any two conditions in \(h_b\)
have a common strengthening there, strict below the first
and of arbitrarily high countable height. For every
\(S\subseteq\lambda\) some such iteration maps a source element
\(s\) to \(S\). This gives a filter and power capture in any
transitive \(\ZF\) inner model containing
the filter and \(\lambda\). To read \(\xi\in S\), take a strict
strengthening in the filter of height above \(\xi\) and test
membership of \(\xi\) in the internal image of \(s\). Agreement
of comparisons to \(b\) gives the same answer for every
such strengthening. Existence of one positive test defines \(S\)
from the filter and the original condition and element.
\item We need the dense-set theorem for the real pointclass
of \(J_0\). Its sets in finite arities are universally Baire by
\cite[Theorem~2.10]{BIMT} and it is closed under complements
and projections by separation in \(J_0\). It is the real pointclass
of the model generated by it and the reals, by the two inclusions.
The projection property we need is the following. Fix a relation
and its projection. In a specified extension, interpreting the
relation and then projecting gives the interpretation of its
projection, for \emph{any} pairs of trees covering that extension.
The pairs need only be available at each prescribed forcing-size
bound \cite[\texttt{StableProjection}, \texttt{UB.canonical}]{Formal}.
For the antecedents see Woodin's productivity theorem in
\cite[Theorem~2.10]{AS} and the marked genericity argument of
\cite[Theorem~2.12, Corollary~2.13 and Lemma~2.14]{AS}.

For the full-\(\ZFC\) order the dense-hit theorem
\cite[\texttt{Construction.hits}, \texttt{Complete.density},
\texttt{Combined973}]{Formal} gives, for each open dense code,
a condition in the dense set admitting the required iteration
to \(b\). Choose the starting supercompact rank and the coverage
bound before choosing trees for the code. The initial certificate
can be realized in an unrestricted extension. The stationary
realization theorem supplies an extension where every positive
set of the anchored terminal ideal is stationary. Its trace on
the starting rank is the old nonstationary ideal, so every old
stationary set remains stationary in that extension. By the truth
lemma, restrict to a cone forcing this for the ground set of all
old stationary subsets of \(\lambda\). This gives the same
extension by an SSP order. The branch and the correct iteration
now reflect by \(\MM\) to a hit in \(V\) at the original \(b\)
\cite[\texttt{FullAnswersRealize}, \texttt{PreservedSection},
\texttt{HitOuter}]{Formal}.
\end{enumerate}
Every dense set in \(J_0\), after taking downward closure, has
such a code by taking the inverse image under the real coding
of countable structures. Thus \(h_b\) meets every such dense set.
Restriction to \(L(\RR)^V\) and the preceding power capture
argument give the assertion for each \(b\).
\end{proof}

\section{Enough choice to postpone the collapse}\label{choice}

The first collapse in the old construction has \(\omega_1\) rows.
To begin instead at \(\omega_2\) we need dependent choice for
\(\omega_1\) successive decisions. At a limit stage the next move
may depend on the whole history. We shall prove this by showing
that the intermediate model \(J_0[h]\) contains every \(\lambda\)-list
in \(V\) of elements of any one of its sets. The difficult case is
a list whose entries have no individual real codes.

\subsection{Small representatives}

Say that \(B\) has the representative property at \(\delta\)
if for \(0<\eta<\delta\) every \(\alpha<t_\delta(\eta)\) has a
fixed representative \(f:\ct X\to\eta\) with \(X,f\in N^B\)
of rank below \(\delta\). The extra demand is membership in the
canonical model.

\begin{lemma}\label{reps}
There is a cofinal family of reflecting extendible cuts in \(M\)
with the representative property. All sufficiently high members
of this family remain reflecting extendible cuts with the
representative property in \(V\).
\end{lemma}
\begin{proof}
Fix one of the original cuts \(\delta\) selected in \sect{site}.
In \(M\) choose an exterior representative \(F\) on an ordinal
\(\xi<\delta\). Take an independent restoration \(M'\)
at the same cut. By appearance and the crossing argument of
\cite[Lemmas~15.1--15.2]{V3}, \(F\) has a fixed value over
\(M'\) after adjoining a small first prefix. Choose in \(M'\)
a representative \(F'\) of that value on \(\xi'<\delta\).
It retains its value there, so the two agree on a club.
A name for countably many club operations can be replaced by
positive decision tables on conditions, tuples and outputs, all
of rank below \(\delta\). Enlarge the second prefix below the cut
to contain these tables and \(F'\). We now have two bounded orders
\(P,Q\) in \(D\) and \((p,q)\) forcing agreement on samples closed
under the named operations. The assertion passes to the bounded
product by agreement of countable samples.

Here is the descent of the value itself. Take a rank in \(D\)
below the cut containing the orders, their product, the power sets
needed for dense sets, the supports and \(p,q\). Include in
the language the ground decision relations for the product names
of the club operations and both function graphs. These relations
belong to \(D\) and are bounded in rank by the orders, inputs and
possible outputs. For each finite application add to its deciding
dense set the conditions incompatible with \((p,q)\). Filters
through the designated conditions exclude that alternative.
For a countable elementary
sample \(s\) of this structure consider filters on \(P\cap s\)
through \(p\) meeting in \(s\) every dense set in \(s\).
A descending cofinal sequence and closure give a total lower bound.
Let \(f(s)\) be the least possible value of \(F(s\cap\xi)\)
decided by an extension of such a bound, with default zero.

Two proposed values agree. Given the two local filters, construct
one local \(Q\)-filter through \(q\) making the product locally
generic with each. For a dense open product set in \(s\) and
\(u\in Q\cap s\), the first conditions admitting a partner below
\(u\) in the dense set are dense and form a set in \(s\). A hit
gives a partner in \(s\) by elementarity. Meet the countably many
resulting requirements and take a bound deciding \(F'(s\cap\xi')\).
Each pair of bounds forces closure of the sample under the promised
operations, since their values on each tuple were decided inside
the sample. Both values equal this one decision.

The construction defines \(f\) in \(D\). In \(M\) club many samples
are closed under witnesses to generic directedness and generic
hits of dense sets. The restriction of the first generic is then
local, and its enumeration is in \(D\). The conditions extending
all its members or incompatible with one of them are dense, by
successively taking refinements and then a bound. The generic
must meet the first alternative. Thus \(f\) agrees with \(F\) on
a club. All supports and graphs have rank below \(\delta\).

For transport, first consider a small proper countably distributive
extension at this height. The canonical model and the labels of
old fixed representatives persist by \cite[Theorems~2.25, 2.28]{BIMT}.
Conversely a canonical witness in the extension is old. Compare
it with an old exterior representative of the same label.
Stationary correctness reflects their club agreement to the ground.

For arbitrary set forcing choose a lower supercompact \(\theta\)
above the forcing, and use a \(\theta\)-tower \(i:B\to R\subseteq U\).
For all sufficiently large supercompacts \(\delta\), \(i(\delta)=\delta\).
Indeed one need count only normalized representatives on ordinal
supports below \(\theta\). For each fixed smaller target there are
fewer than \(\delta\) such functions, and each function into
\(\delta\) has bounded range. Thus the assertion at \(\delta\)
transfers to \(R\).
The structures in \(R,U\) agree, with common countable lists and
stationary correctness \cite[Theorem~2.3 and Corollary~2.19]{BIMT}.
To verify label persistence, take in \(R\) the increasing system
of fixed representatives up to and including the constant
\(\eta\), allowing values in \(\eta+1\) at the endpoint. The old
club inequalities persist, giving lower bounds for all labels.
For a label \(\alpha\) choose a bounded \(U\)-representative \(r\)
of \(\alpha\). By \cite[2.31]{BIMT} it lies in a small countably
closed extension of \(R\) stationary correct below \(\delta\).
By induction each earlier representative is strictly below \(r\)
on a club in \(U\). Reflect these inequalities separately to this
extension. There the old labels persist, so \(r\) has value at least
\(\alpha\) in every outcome. The old representative at \(\alpha\)
is therefore at most \(r\) on a club, also in \(U\). This proves
the upper bound, including at the constant. The previous two-way
argument now applies to \(R,U\).

By \cite[2.32]{BIMT} the tower extension and a collapse below
\(\theta\) have a common further proper countably distributive
extension. Take \(\delta\) above the sizes of these forcings.
The property thus agrees between \(B\) and its collapse extension.
Fix the two comparisons, for \(M\) and its extension \(V\).
Above both size bounds absorb the preliminary forcing into the
lower L\'evy collapse as in \sect{absolute}. Homogeneity decides
the single sentence about the representative property with
\(\delta\) checked. This transfers the property at each sufficiently
high cut of the original family. Reflection and extendibility lift
as in \sect{site}.
\end{proof}

\subsection{Separating two measures with one sampled function}

Here is the first-order assertion that we will transport from
\(D\) to \(J_0\). In it, \(\quasi_X\) is the unique measure of
Theorem~B(iv). Call a subset a separator if the two ultrafilters
give it opposite verdicts.

\begin{lemma}\label{separate}
In \(D\), let \(u,v\) map \(\ct X\) to measures on \(\eta>0\),
with \(u\ne v\) almost everywhere. There is \(Y\supseteq X\)
such that for \(\quasi_Y\)-almost every \(s\) some function
\(e\in s\) and some \(z\in s^\omega\cap\dom(e)\) give a separator
\(e(z)\) for \(u(s\cap X),v(s\cap X)\).
\end{lemma}
\begin{proof}
Suppose otherwise. Choose the witnesses below a reflecting cut
\(\delta\) of \lem{reps}. Enumerate the measures in their definable
Ketonen wellorder of length \(\tau<\delta\). In a tower outcome
\(j:M\to R\subseteq U\), put \(D^*=N^R=N^U\). The two measures
\(j(u)(j[X]),j(v)(j[X])\) in \(D^*\) are distinct. Their indices
in the moved enumeration are fixed across outcomes. For either
index in one outcome take its representative from \lem{reps}
with bound \(\tau\). Equality with the index function is a ground
canonical test on the joint support. The club ultrafilter decides
it, and since it holds in this outcome it holds in all. Failure
of the lemma would exclude every separator of the form
\(j(e)(z)\) with \(e\in D\) of rank below \(\delta\) and \(z\)
a list from a pointwise image \(j[Y_0]\) of a similarly bounded
set. Apply failure to \(X\cup Y_0\cup\{e\}\).

\phead{A ground separator}
Pass to a collapse extension \(M[l]\) whose expanded canonical
model agrees with the one in the tower comparison
\cite[Theorem~2.3]{BIMT}. Write \(I_0=t_\delta(\eta)\).
Let \(U_0,U_1\) be the two measures on \(I_0\) in this canonical
model, in the order given by \(u,v\). Choose a canonical
\(A\in U_0\setminus U_1\). We shall find a separator in \(M\)
by looking at countably many evaluations of one name for \(A\) in the
\emph{same} collapse extension.

Use finite conditions on \(\omega\times\delta\), with values below
the column index. For \(n<\omega\) let \(\pi_n\) exchange rows
\(0,\ldots,n-1\) with rows \(n,\ldots,2n-1\) in every column,
fixing the rest. Include \(\pi_0=\mathrm{id}\). Each
\(l_n=\pi_n^{-1}[l]\) gives the same extension. Moreover, every
ground condition \(r\) belongs to some \(l_n\). Indeed the union
of the cones below \(\pi_n(r)\) is a dense set in \(M\), since for
any second condition we can take \(n\) above all row indices in
both conditions.

Choose an \(M\)-name \(\tau\) for \(A\) and \(p\in l\) forcing
that \(\tau\) is a canonical subset of \(I_0\). Let \(A_n\)
be \(\tau[l_n]\) when \(p\in l_n\), and empty otherwise.
Each \(A_n\) is canonical. Countable closure puts the whole
sequence in the canonical model, where we intersect the sides
of these tests belonging to \(U_0\). The intersection \(T\)
belongs to \(U_0\) by countable completeness. Since \(A_0=A\),
we have \(T\subseteq A\) and hence \(T\notin U_1\).

Why is \(T\) in \(M\)? Fix \(x\in T\). For \(y\in I_0\) we have
\[
 y\in T\quad\Longleftrightarrow\quad
 \forall r\le p\ \bigl(r\forces\ck x\in\tau
                 \ \longleftrightarrow\ r\forces\ck y\in\tau\bigr).
\]
Equality of the decision columns gives the same answers to
every test by directedness and the truth lemma. If the columns
differ, strengthen a condition witnessing this to force opposite
answers. Some \(l_n\) contains that strengthening, hence contains
\(p\), so \(A_n\) distinguishes the points. The right side defines the equivalence class of \(x\) using
only ground parameters. Thus \(T\in M\). Homogeneity with the two fixed
indices and checked \(T\), followed by tower comparison, makes
\(T\) a separator in every outcome
\cite[\texttt{Orbit}, \texttt{GroundSeparator}, \texttt{MeasureLocal}]{Formal}.

\phead{Recovering the checked set}
Represent \(T\) in one outcome. By the truth lemma there are
a stationary condition \(d\) on an ordinal \(I<\delta\) and a
function \(F:\ct I\to\pow(\eta)^D\) such that
\(d\forces j(F)(j[I])=\ck T\). Here one pulls the supporting sets
to a common ordinal support and uses the empty default off the
correct type. By the low-name theorem for the original cut
\cite[Lemma~14.2]{V3}, take names \(\dot d,\dot F\) of rank below
\(\delta\). Enlarge the bounded original prefix \(P\) below
\(\delta\) to contain both names' supports, and write \(K\)
for its generic. Then \(d,F\in D[K]\).
In an outcome through \(d\) put \(A=j[K]\) and \(s=j[I]\).
Both are in \(D^*\) by countable closure. In \(j(P)\) write
\(p\le^*q\) when every extension of \(p\) is compatible with \(q\).
The following set in \(D^*\) is nonempty.
\[
 Q=\{p:(\forall q\in A)\ p\le^*q,\quad
                 p\forces s\in j(\dot d)\}.
\]
Indeed \(j(K)\) is generic over \(D^*\) and contains \(A\). The
conditions separatively below all of \(A\) or incompatible with
one member are dense. Now strengthen in \(j(K)\) to force the seed
membership. Any generic \(k\) through a member of \(Q\) contains
\(A\) by density, so evaluation of moved names lifts \(j\) to
\(D[K]\to D^*[k]\).

For \(\alpha<t_\delta(\eta)\) take a canonical representative \(h_0\)
on \(Y_0\) from \lem{reps}. On samples of \(I\cup Y_0\) the test
\[
 a\cap I\in d\ \Longrightarrow\
 \big(h_0(a\cap Y_0)\in F(a\cap I)\ \longleftrightarrow\
                                      \alpha\in T\big)
\]
contains a club in \(M\). A stationary set of failures would give
a strengthening of \(d\) forcing the opposite verdict at
\(\alpha\), contrary to its choice. With its sign fixed this test belongs to \(D[K]\). Take a later
\emph{bounded} prefix containing the club operations. There the
player enforcing closure in the union game can include at each
turn the values of all the operations on finite tuples from
the earlier moves. The union is closed. This direction of the
proof of \cite[Lemma~16.2]{V3} uses only the available \(\DC\).
The intervening set quotient has a countably closed separative
modification and preserves \(\DC\)
\cite[Lemma~13.2 and Corollary~13.3]{V3}. Thus
\cite[Lemma~16.1]{V3} pulls the name for this strategy back to
winning referee instructions in \(D[K]\).

In \(U\) enumerate the pointwise seed by opposing singleton moves,
using the preimages on the source side. Follow the source instructions,
choosing legal answers at finite stages. Name all entries from one
set of \(P\)-names, by taking possible members of a name bounding
the moves, states and answers. The countable sequence of moved names
is in \(D^*\) \emph{before} adjoining \(k\). Its evaluation gives
the entire lifted transcript in \(D^*[k]\). Each source move was
countable and hence moves pointwise. The union is exactly the seed.
The lifted test now gives the correct sign at \(\alpha\) for every
such \(k\). Consequently
\[
 T=\{\alpha<t_\delta(\eta):(\exists p\in Q)\
                      p\forces \ck\alpha\in j(\dot F)(\ck s)\}.
\]
The calculation uses just moved parameters and \(A,s\).
In \(D\) fix the disjoint union of \(P\) and \(I\) with tags and
one dummy symbol. On a countable list from this alphabet perform
the displayed forcing calculation with the two ranges, using
\(\dot d,\dot F\) and returning a subset of \(\eta\), with
empty default for malformed data. The alphabet, list space and
output space have rank below \(\delta\), so the graph does too.
Its image evaluated at the tagged enumeration of \(A,s\)
gives \(T\), the excluded separator.
\end{proof}

\subsection{From a countable reading to a long list}

\begin{proposition}\label{lists}
Put \(E_0=J_0[h]\) as in \prop{preparation}. Every \(\lambda\)-list
in \(V\) of elements of a fixed \(E_0\)-set belongs to \(E_0\).
In particular \(E_0\models\DC_\lambda\).
\end{proposition}
\begin{proof}
By invariance \lem{separate} holds in \(J_0\). Take a reflecting
cut \(\delta\) of \lem{reps} in \(V\), and put \(A=J_0\cap V_\delta^V\).
In a tower outcome \(j:V\to R\subseteq U\) write \(J^*=N^U\),
\(Z=j[A]\). For \(0<\eta<\delta\) consider all subsets of \(j(\eta)\)
of the form
\begin{equation}\label{read}
                 j(e)(z),\qquad e\in A,\quad z\in Z^\omega\cap\dom(j(e)).
\end{equation}
The collection may be external to \(J^*\). It separates all
\(J^*\)-measures on \(j(\eta)\). Represent their indices by
\lem{reps}, use the ground enumeration
on a joint support, and apply \lem{separate}. Indeed the agreement
test for the two source functions is canonical. By the club
ultrafilter either agreement or disagreement contains a club.
The seed belongs to the image of every such club, so disagreement
there rules out a club of agreement. By reflection take the
enlarged support inside \(A\). The moved assertion at its seed
gives exactly \eqref{read}.

\phead{Countable determination}
Every \(J^*\)-predicate \(T\) on \(j(\eta)\) is determined by
countably many tests \eqref{read}. To see this, sample the tagged
union of the \(J^*\)-predicates and \(J^*\)-measures on this ordinal.
On a club, every point agrees on the sampled predicates with a
sampled measure. Otherwise the internal failure test is large for
the restricted club ultrafilter. Push this ultrafilter forward by
the least failing point, using zero as default. This gives a measure
\(u\) in \(J^*\). For each predicate the chosen point agrees with
\(u\) on a club. Diagonal intersection and requiring \(u\) itself in
the sample contradict failure.

In \(U\) take a countable elementary hull containing \(T\), the
external family and the club operations. Two points agreeing on
the sampled family and disagreeing on \(T\) yield sampled measures
disagreeing on \(T\). By elementarity some sampled family member
separates these measures, a contradiction. The determining list
lies in \(J^*\) by closure. Its realized patterns are wellorderable
by least realization, hence countable there. One real thus codes
which patterns give \(T\).

There is consequently a single operation
\(H_0:\RR\times A^\omega\to A\) in \(J_0\) such that for every
\(f:\lambda\to A\) in \(V\),
\begin{equation}\label{decoder}
             j(f)(\lambda)=j(H_0)(r,z)
             \quad\text{for some }r\in\RR^U,\ z\in Z^\omega .
\end{equation}
Indeed the range of \(f\) is rank bounded below \(\delta\).
By reflection choose in \(A\) a surjection from some \(C_\eta\)
onto a nonempty canonical rank containing that range. Apply the
previous paragraph to a preimage under the moved surjection.
The operation reads the surjection, \(\eta\), the test functions
and their argument lists by flattening countably many lists with
integer pairing. It forms the predicate from the selected patterns
and applies the surjection. Use the empty set on invalid data.
Only the individual entries must be pointwise images.

\phead{Obtaining one list on a club}
Fix \(f\) and a stationary \(S\subseteq\lambda\). Take a tower
outcome through \(S\). The preimages of the entries of \(z\) in
\eqref{decoder} lie in one smaller nonempty canonical rank \(A_0\),
since \(\delta=\omega_1^U\). Thus stationarily many samples \(a\)
on \(\lambda\cup A_0\) satisfy
\[
 a\cap\lambda=\alpha\in S,\qquad
 f(\alpha)=H_0(r,z')\quad
 \text{for some }r\in\RR,\ z'\in(a\cap A_0)^\omega .
\]
Indeed the seed satisfies the moved test and belongs to every
moved club. Apply weak reflection in \(V\) from \(\MM\)
\cite{FMS,Formal} to a support of size \(\lambda\) containing
\(\lambda\) pointwise. Enumerate it in length \(\lambda\).
On a club the initial images have the correct trace, by closure
under the enumeration and least preimages. Replacing values
outside \(A_0\) by a default gives \(b_S:\lambda\to A\) with
\(f(\alpha)\in H_0[\RR\times(b_S[\alpha])^\omega]\) on a stationary
subset of \(S\).

Take a maximal antichain of such pieces modulo \(\NS_\lambda\).
By saturation in \(V\) it has size at most \(\lambda\). Interleave
the associated lists by pairing to get \(b\). On a club of \(\alpha\)
the initial image contains the initial images for every index
below \(\alpha\), and some such piece contains \(\alpha\). Otherwise
the complement of the diagonal union contradicts maximality.
Thus one list works on a club.

\phead{Removing the exceptional indices}
Take a countable elementary hull \(K\) in \(V\) containing
\(A,H_0,\lambda\) and a prescribed list \(f_0\). In \(J_0\) close
an enumeration of \(K\cap A\) under \(H_0\) by real-coded
well-founded trees on finite integer sequences. Leaves select
enumerated entries, and internal nodes carry reals and apply
\(H_0\) to the ordered list of child values. Root values form a
real image \(Y\) in \(J_0\). It is closed under \(H_0\) even on
\(V\)-lists from \(Y\), since such lists are in \(J_0\) and
\(\DC\) there supplies countably many witnessing trees.

Take the least \(\alpha\) at which any list \(\lambda\to A\)
in \(K\) leaves \(Y\), say \(f\). Then \(\alpha\ge K\cap\lambda\)
and every club \(B\in K\) on \(\lambda\) contains \(\alpha\).
Indeed otherwise \(\beta=\sup(B\cap\alpha)<\alpha\) and the first
point of \(B\) above \(\beta\) exceeds \(\alpha\). In \(K\) tabulate
countable enumerations of the first points of \(B\) strictly above
each index. At \(\beta\) some integer column takes value \(\alpha\).
Composing \(f\) with that column gives earlier failure, even though
\(\beta\) need not be in \(K\). Now choose in \(K\) the witnessing
\(b\) and club for \(f\). At \(\alpha\) minimality gives
\(b[\alpha]\subseteq Y\), so closure gives \(f(\alpha)\in Y\).
This contradiction proves \(\ran(f_0)\subseteq Y\).

Choose the initial cut above the prescribed \(J_0\)-set. In \(V\)
select real preimages for the entries. A \(\lambda\)-list of reals
is coded by a subset of \(\lambda\), hence belongs to \(E_0\)
by \prop{preparation}. Evaluation gives the original list.
For an arbitrary nonempty \(E_0\)-set use the immediate subnames
of one name as a \(J_0\)-domain surjecting onto it in \(E_0\),
with an arbitrary default for inactive names. Choose preimages
in \(V\) and repeat. Shorter lists agree by padding. Thus every
total history rule of length \(\lambda\) in \(E_0\) remains total
in \(V\), where choice supplies a solution. That solution belongs
to \(E_0\).
\end{proof}

\subsection{The choice of the actual filter}\label{actualfilter}

The model \(E_0\) has the same reals and subsets of \(\lambda\)
as \(V\). They therefore have the same next cardinal, by coding
wellorders of subsets of \(\lambda\). We must still find a
listing in \(E_0\) itself. The exterior's wellordering need not
belong to the inner model.

\begin{lemma}[Listing in the inner model]\label{powerlist}
Let \(V\) be a countable transitive model of \(\ZFC+\MM\) with
unbounded extendibles. Write \(\lambda=\omega_1^V\) and
\(\theta=\omega_2^V\). Let \(B\) be a transitive inner model
of \(\ZF\) of the same height, with the same reals and subsets
of \(\lambda\). There is in \(B\) a surjection from \(\theta\)
onto \(\pow(\lambda)\).
\end{lemma}
\begin{proof}
Fix \(A\subseteq\lambda\) stationary and costationary in \(V\).
We use Larson's array theorem~\cite[Theorem~3.13]{Array}
in the form of \cite[\texttt{LarsonBlock}, \texttt{LarsonArray}]{Formal}.
For each \(X\subseteq\lambda\) there are stationarily many
\(z\in(\lambda,\theta)\) of cofinality \(\lambda\) in \(V\)
such that for every generic ultrapower \(j\) by the nonstationary
ideal on \(\lambda\),
\[
                 z\in j(A)\quad\Longleftrightarrow\quad
                 \lambda\in j(X).
\]
Indeed \(\MM\) gives the strong reflection principle at \(\omega_2\)
used in Larson's theorem. Take the stationary members of
\(\{X,\lambda\setminus X\}\) as the maximal disjoint antichain,
assigning them \(A\) and \(\lambda\setminus A\), respectively.
Exactly one retained side belongs to the generic ultrafilter,
and \(X\) belongs to it precisely when \(\lambda\in j(X)\).
This gives the equivalence, including when one side is nonstationary.

We give a direct version of the decoding step of
\cite[\texttt{InnerSize.power}]{Formal}. No sequence of
ultrapowers is needed in \(B\).

For \(\lambda<z<\theta\) there is in \(B\) a surjection
\(e:\lambda\to z\), by coding a wellordering of a subset of
\(\lambda\) of order type \(z\) in \(V\). Define
\(f_e(\alpha)=\operatorname{otp}(e[\alpha])\) for \(\alpha<\lambda\).
Then \(j(f_e)(\lambda)=\operatorname{otp}(j[z])=z\), since the
first \(\lambda\) values of \(j(e)\) enumerate the pointwise
image \(j[z]\). Write \(X=_{\rm cl}Y\) if \(X,Y\) agree on a
club. In \(B\) put
\[
 R(X,z)\quad\Longleftrightarrow\quad
 \lambda<z<\theta\ \land\
 (\exists e:\lambda\twoheadrightarrow z)\; X=_{\rm cl} f_e^{-1}[A].
\]
For any two enumerations of \(z\), the initial images agree on
a club, by closure under maps translating indices in both directions.
Thus two sets related to the same \(z\) agree on a club. Conversely
every \(X\) occurs. Take an index \(z\) from the array theorem
and any such \(e\) in \(B\). If the two sets in the test disagreed
on a stationary set, forcing below it would give opposite membership
decisions at \(\lambda\), contradicting the displayed equivalence.
Club agreement is absolute by the common power set.
In this way the graph of \(R\) belongs to \(B\) by separation,
without choosing an enumeration for every \(z\) at once.

In \(V\) take pairwise disjoint stationary sets \(S_i\subseteq
\lambda\) for \(i<\lambda\). The entire sequence belongs to \(B\)
by coding on \(\lambda\times\lambda\). In \(B\) form by separation
the following graph on \(\theta\times\pow(\lambda)\).
\[
 (z,F)\in H\quad\Longleftrightarrow\quad
 R\left(\bigcup_{i\in F}S_i,z\right).
\]
Every \(F\) occurs because every subset of \(\lambda\) occurs
in \(R\). If \((z,F),(z,F')\in H\), an index in
the symmetric difference would give a stationary set on which
the two unions disagree, contradicting club agreement for sets
related to the same \(z\). Thus \(H\) is functional.
Assigning \(\varnothing\) at missing arguments completes the surjection.
\end{proof}

Apply \lem{powerlist} with \(E_0\) inside \(V\). Keep the reals in the
listing, using a fixed real for other entries. Any shorter
listing would give one of length \(\lambda\) by composing with
an enumeration of its domain, and this would hold also in \(V\),
contrary to Martin's Maximum~\cite{FMS}. Thus
\(\mathfrak c^{E_0}=\omega_2^{E_0}\).

The three assertions of full-history choice, this arithmetic, and
capture of the first uncountable power set by the real model
extended by the actual filter are forced over \(J_0\). For the first
two use cone homogeneity. For the third, if two conditions forced
opposite answers, pass to isomorphic stronger cones. Corresponding
generics give identical extensions of \(J_0\) and also identical
extensions of \(L(\RR)^V\), since the map belongs to that smaller
model. This second equality handles the filter parameter. Express
all three assertions by the forcing relation for the parameter-free
order, using the canonical name for the generic. Invariance transfers
them to \(D\). Homogeneity fixes the ordinal \(\gamma\) that will
be second uncountable there.

We retain one more assertion. In \(E_0\) the actual \(h\) has the
common mark and plain member of \prop{preparation}. Indeed each
iteration through \(\lambda\) has a code of size \(\lambda\) in \(V\).
Its well-founded collapse and all club tests are available from
subsets of \(\lambda\). Collection gives a set of records covering
\(h\) without a choice function on \(h\). Thus \emph{some} condition
forces this assertion of the generic. Transfer the existential
forcing sentence to \(D\) and fix such a condition \(p_*\) there.
No invariance of the mark under a cone map is required.

All reals of \(M\) belong to \(D\). Thus \(\Pmax\) is literally
the same order and we may take \(g\) generic over \(M\) through
\(p_*\). Put \(E=D[g]\). It has the same reals and countable lists
of \(D\)-elements as \(D\) by countable closure and dependent choice.
The common \(L(\RR)\) satisfies \(\AD\) by the real codes of integer
strategies in \(D\). We have proved
\begin{equation}\label{initial}
 E\models\DC_\kappa\land(\mathfrak c=\omega_2=\gamma),
 \qquad \pow(\kappa)^E=\pow(\kappa)^{L(\RR)[g]} .
\end{equation}
Here \(\kappa=\omega_1^D=\omega_1^M=\omega_1^E\). In particular
\(g\) witnesses \((*)\) already in \(E\).

\Needspace{10\baselineskip}
\section{Two restorations and one intersection}\label{mixed}

\subsection{Running the second recursion}

We must restore choice and unboundedly many extendibles without
adding an \(\omega_1\)-listing of the reals. We also need the
intersection calculation in \S5.2. For this we arrange that
each bounded part of \(H\) is generic over \(M[g]\).

Call a regular uncountable cardinal \(r\) a level if
\(\DC_\tau\) holds for every \(\tau<r\). In \(E\), \(\gamma\)
is a level by \eqref{initial}. Indeed a rule of length of cardinality
at most \(\kappa\) can be followed in successive blocks by induction
on the length and dependent choice on the cofinal sequence of blocks
\cite[Lemma~12.1]{V3}. If \(\gamma\) had smaller cofinality, choosing
listings of the ordinals in a cofinal sequence would list \(\gamma\)
in length \(\kappa\).

Over \(E\) run the iteration of \cite[\S\S12--14]{V3} from the
trivial order with initial row cardinal \(r_0=\gamma\). We describe
the changes to that proof. At a level \(r\) the next order consists
of graphs
\[
 \dom(q)\subseteq r\times d,\qquad |\dom(q)|<r,\qquad
                     q(\xi,\beta)\in V_{1+\beta},
\]
ordered by extension in the current universe. Use the least \(d>r\)
forced by the prefix to be regular uncountable and to become a level
after this collapse. Existence follows from the one-step theorem
\cite[Proposition~12.3]{V3}. Its proof needs the two elementary
ranks and the full graph of the rank map. After the leading step the
graph is obtained by evaluating the two coordinates of the old graph
on names with the same \(g\). The ranks and their elementary
inclusions lift by \sect{site}. Each column covers its old rank
by density, since a new prescribed value can be inserted at a fresh
row. Least preimages therefore wellorder those ranks.

At a limit \(i\) take the direct limit if \(i\) is uncountable,
no subset of an \(E\)-rank below \(i\) maps cofinally to \(i\)
in \(E\), and all earlier orders have rank below \(i\) with row
cardinals below \(i\). Otherwise take the inverse limit. Thus at
each direct cut supports must be bounded. For \(\sigma=\sup_{b<i}r_b\)
take \(\sigma\) if regular, and otherwise \(|\sigma|^+\), computed
in the prefix extension. The homogeneity and quotient arguments
of \cite[Lemmas~13.1--13.2 and Corollary~13.3]{V3} give a decided
level. In detail the quotient after stage \(b\) adds no lists of
old elements of length \(<r_b\). Given such a length, the separative
modification permits coordinatewise unions below the prefix filter,
and the support test bounds the unions at later direct cuts.
Dependent choice at that length suffices for successive decisions.
Thus choice holds at every length below \(\sigma\) by taking a
sufficiently late \(b\) and following the rule on names for moves.
If \(\sigma\) is singular one more application of the blocks argument
gives the successor level. This is precisely the recursion of
\cite[\texttt{TailComplete}, \texttt{TailAppearance}]{Formal}.
Only the zero record has changed.

We will also use a stronger bound at the empty prefix. Every
directed list of length \(<\gamma\) in a bounded order has a literal
lower bound in \(E\). Recursively take names for the unions of the
coordinate graphs. Below the merged earlier coordinates each pair
agrees, since a listed common refinement projects to a witness of
agreement. The list of domains has length below the current regular
row cardinal and hence small union. At a direct cut the indices
of the list form a set of rank below the cut. A cofinal union of
supports would give a cofinal map by taking their individual bounds.
This verifies legality at limits. At coordinates use the normalized
graph names of \cite[\S13.2]{V3}, whose entries record the two
indices and a possible value with its deciding condition. This
takes the whole given list as input and needs no simultaneous
choices of equivalent names.

Put \(V'=M[g]\). It has only old countable lists of \(E\)-letters.
Lift a list to names from a fixed \(D\)-set using choice in \(V'\).
The lifted list belongs to \(M\) by closure of the leading order,
then to \(D\) by the original restoration. Evaluate with \(g\).
Thus the bounded orders of the new iteration are countably closed
also in \(V'\). Choose the presenting generic \(H\) for the new
restoration meeting in addition every lifted dense requirement
of \(V'\) at each bounded prefix. There are only countably many
externally and the projections are complete by pasting a stronger
prefix to the old tail. Put \(W=E[H]\).

\phead{Regularity at the marked cuts}
Before applying the rank argument of \cite[\S14]{V3} over \(E\),
we need a bound in the prefix extensions. Write \(P_i\) for the
order through the first \(i\) stages of the second iteration.
At each selected cut \(\delta\) we claim the following.
\emph{In every \(P_\delta\)-extension of \(E\), every partial
map from \(X\) into \(\delta\) has bounded range whenever
\(X\in V_\delta^E\).} It suffices to prove this for total maps,
by filling any gaps with zero.

Use the auxiliary embedding \(j:S\to T\) of \sect{site} with
critical point \(\delta\) and \(j(\delta)=\theta\).
Here \(S,T\) are elementary ranks of \(E\). In particular \(j\)
fixes \(X\) and each of its elements. For a map \(f:X\to\delta\)
in \(S\), the range of \(j(f)\) is bounded by \(\delta<\theta\),
since \(j(f)(x)=f(x)\) for every \(x\in X\). Reflect back along
\(j\), then transfer the assertion for all such maps from \(S\)
to \(E\). Applying this to subsets of lower ranks gives the
ground-model boundedness test for a direct limit. Reflection at
\(\delta\) bounds the earlier orders and row cardinals. Thus the
cut is direct and every condition in \(P_\delta\) has rank below
\(\delta\).

The recursion is parameter-free, so \(S\) computes \(P_\delta\)
correctly and \(j(P_\delta)=P_\theta\), including the order
relations. Each condition of \(P_\delta\) is fixed individually.
In \(S\) take any table \(F\subseteq X\times\delta\times P_\delta\)
such that compatible conditions give equal answers at the same
argument. Consider an entry \((x,i,p)\) of \(j(F)\).
Project \(p\) to \(r=p\mathbin{\upharpoonright}\delta\).
In \(T\) there is an entry at \(x\) with condition compatible
with \(r\), witnessed by \(p\) itself. Since \(x,r\) are fixed,
elementarity gives an entry \((x,t,q)\) of \(F\) with \(q\)
compatible with \(r\). By pasting, \(q\) is compatible with \(p\).
The entry \((x,t,q)\) is fixed, so it also belongs to \(j(F)\).
Consequently \(i=t<\delta\).

Thus \(\delta\) bounds all answers of \(j(F)\), and reflection
gives a bound below \(\delta\) for \(F\). The statement that
\emph{every} such table has a bound transfers from \(S\) to \(E\).
For any name for a map as in the claim, take the table of all
decisions of its values below a condition forcing it to be such
a map. Compatible decisions agree, and the truth lemma puts every
actual value among these answers. This proves the claim
\cite[\texttt{StageRegular}, \texttt{LinkRegular}]{Formal}.

\phead{Low names}
The rank of a name here is its cumulative hierarchy rank as a
set of pairs. It takes account of the conditions and their support
coordinates. In any such prefix extension, for each \(\alpha<\delta\) there
is a single bound below \(\delta\) on the ranks of names needed
to represent all elements of \(V_\alpha\). The assertion is
vacuous at zero. At a limit take the least successful bound for
each smaller rank and use the claim on the limit ordinal itself.
For the successor step let \(B\) be the ground set of all names
below a successful bound for \(V_\alpha\). All these names use
a common smaller prefix, since the coordinates of conditions
occurring in them are bounded by their ranks.

If \(B\ne\varnothing\), choose a later prefix \(b<\delta\)
where a column has listed \(B\) in length less than \(r_b\).
Indeed, the levels are cofinal in \(\delta\), and a column can
cover a rank containing \(B\). Restrict the listing to \(B\),
filling gaps with its first listed member. The remaining quotient
adds no subsets of \(B\), by applying the list bound to characteristic
functions along this listing. For \(x\subseteq V_\alpha\) the set
of names in \(B\) evaluating to members of \(x\) therefore has
a \(P_b\)-name \(\tau\). A name for \(x\) is
\[
  \{(\nu,p)\in B\times P_b:
           p\forces_{P_b}\check\nu\in\tau\}.
\]
Its rank is bounded in terms of \(B,P_b\) alone, below \(\delta\).
If \(B\) is empty, only the empty subset is needed.

Consequently every smaller rank is wellorderable with size
below \(\delta\), by listing the corresponding names in a later
column and taking least representatives. For Replacement in the
rank of height \(\delta\), compute the image by set satisfaction
in the prefix extension. List the domain by a smaller ordinal
and apply the bound to the ranks of the values. This proves the
required rank model of \(\ZFC\), with exactly the values of low
names, since evaluation cannot increase rank
\cite[\texttt{TailEstimates}]{Formal}.

\phead{Passing to the union}
For each fixed formula use the bounded forcing translation
of \cite[\S14]{V3}. Atomic tests use a common prefix.
A condition forces \(\neg\varphi\) exactly when no refinement
forces \(\varphi\). Existence requires a dense set of refinements forcing an
instance with a bounded name. The presenting generic meets the
decision and witness requirements, giving the truth lemma by
induction. The same translation over \(V_\delta^E\) computes truth
at the cut by the low-name result. Since \(V_\delta^E\prec E\),
the translations agree on low parameters. A condition witnessing
truth at the cut thus witnesses truth in \(W\), also for negations.
The cut ranks are elementary in \(W\) and exhaust it, giving
\(\ZFC\) there.

The two lifts of \cite[\S14]{V3} now apply. Each source and target
height used in these lifts has its own auxiliary embedding by
\sect{site}, so the cut estimates hold there for every prefix
generic. For a rank map \(k\) with critical point \(a\), source
height \(b\) and \(a<b<k(a)\), each \(p\in P_b\) satisfies
\[
 k(p)\mathbin{\upharpoonright}k(a)
   = k(p\mathbin{\upharpoonright}a)
   = p\mathbin{\upharpoonright}a .
\]
Thus the images have empty support on \([a,k(a))\). By stage
\(k(a)\) the source generic through \(b\) is available, so the
tails of its images can be merged starting there, using the
support and row bounds of the master condition argument. The final
change of generic fixes the prefix. Restricting the lifted maps to
the required ranks gives graphs in the union. This yields unbounded
extendibles and small appearance at the common cuts
\cite[\texttt{TailRestored}, \texttt{Simultaneous}]{Formal}.

In particular \(W\) has no new lists of \(E\)-elements of length
below \(\gamma\), by bounded appearance and the empty-prefix
quotient. It preserves \(\kappa,\gamma\), since a collapse of
either would require such a list. It preserves \(\pow(\kappa)^E\)
and the continuum computation in \eqref{initial}. Thus \(g\)
witnesses \((*)\) in \(W\) as well. In \(M\) a column covering the
old reals at the initial level \(\kappa\) gives CH by list agreement.
Both worlds have the same ordinals and countable lists of \(D\)-elements.

\subsection{The intersection and the mixed extensions}

Each original bounded filter \(G_b\) is generic over \(E\).
Indeed \(g\) is generic over \(M\supseteq D[G_b]\), so we may
interchange the two set generics over \(D\). Now \(E[G_b]\subseteq V'\),
and each bounded \(H_c\) is generic over \(V'\). Interchange once
more over \(E\). It follows that \(G_b\) is generic over \(W\),
since each dense set there occurs in some \(E[H_c]\). These
interchanges work in \(\ZF\). Below a condition forcing a named
set dense, the projection of its positive membership decisions
below any stronger condition is dense in the other order. Meeting
these projections makes the reverse sections dense, as required.

For mutually generic set extensions the intersection is the
ground. To recall the argument, induct on rank for common sets.
Their members are common by transitivity, so the set is a subset
of an old rank. A product condition forcing equality of the two
names decides membership of each ground element on either side.
Opposite possible decisions on one side could be paired with the
same decision on the other. Separation in the ground recovers the
set. Applying this first over \(E\) to \(G_b,H_c\) and then over
\(D\) to \(G_b,g\), with \(b,c\) large enough for the object, gives
\begin{equation}\label{meet}
                         M\cap W=D .
\end{equation}
Since \(D\) satisfies determinacy for reals it cannot wellorder
its reals. Neither exterior equals \(D\), so neither contains the
other.

\subsection{Identifying the expanded structure}

Compare \(V'\) with \(W\) over \(E\). The leading forcing is
countably closed in \(M\), so \(\Ber^{V'}=\Ber^M\) by
\cite[2.25]{BIMT} and club preservation. The carrier of
\(\Ber^W\) is contained in \(E\) by the single-restoration
containment argument of \cite[\S15]{V3} applied to the tail
\cite[\texttt{PairedRestorations}]{Formal}. We give the reverse
comparison explicitly because equality of theories would be too weak.

Take the two systems \(V'[H_c]\) and \(W[G_b]\). Their unions agree.
A name in one base occurs at a bounded stage of the other
construction, and can be evaluated in the corresponding extension.
For \(V'\) first take an \(M\)-name for the leading forcing.
Below a common extendible cut the same assertion about individual
objects of smaller rank holds with small opposite prefixes, by
small appearance and the rank bound on names for the small leading
forcing. All these extensions agree on countable samples of
supports in \(E\). A club on such a support moves to a sufficiently
late opposite stage and remains a club by list agreement. To
reflect a club verdict to an earlier stage, the actual intervening
quotient is countably closed. For a descending list in the quotient
its earlier restrictions form an old countable list in the prefix
filter. The dense alternative used in \lem{reps} puts a total
bound in that filter. Paste it to the unions in the later coordinates.
Stationary complements therefore persist. Consequently any common
test has the same club verdict in the two systems.

\begin{lemma}[Crossing twice]\label{twice}
Fix a common cut \(\delta\) and \(0<\eta<\delta\). On ordinal
supports below \(\delta\), a fixed representative with values in
\(\eta\) in either base remains fixed in a small opposite prefix
extension containing it at this cut, with the proper countably
distributive orders of the mixed comparison. Its
numerical value need not be identified across the two bases.
\end{lemma}
\begin{proof}
Write \(f\le_{\rm cl}h\) and \(f<_{\rm cl}h\) for the weak and
strict club comparisons. On its own side a fixed representative
keeps its label in small proper countably distributive extensions
\cite[Theorem~2.28]{BIMT}. Here the relevant bounded orders are
countably closed on the side where they are used, and their
ranks are below \(\delta\).
Every needed label in such an extension is represented in its base,
including bounds given by constants \cite[Lemma~15.1]{V3}.
For the crossing argument use ordinal supports below the cut.

If the left-to-right assertion fails, take the least left label
\(\alpha\) admitting a counterexample \(f\). Thus \(f\) varies on
the right. Represent its least possible right value by \(h\) from the
right base. Then \(h\le_{\rm cl} f\) but \(h\not<_{\rm cl} f\),
and \(f\not\le_{\rm cl} h\). Transfer these comparisons to a small
left extension containing \(h\). There \(h\) sometimes equals
\(\alpha\) and sometimes falls below it. Represent its least value
there by a left-base \(k\) of label \(\beta<\alpha\).
We have \(k\le_{\rm cl}h\) but \(k\not<_{\rm cl}h\), and
\(h\not\le_{\rm cl}k\). Crossing back, \(h\) is fixed so \(k\)
varies on the right. This contradicts minimality of \(\alpha\)
among left labels witnessing failure. The other direction uses
the same argument with the bases exchanged.
\end{proof}

Let \(S\subseteq\eta\) be canonical in one base, with \(\eta>0\),
and choose a common cut \(\delta>\eta\). The set \(S\) belongs to
\(E\) by containment. For each position below \(t_\delta(\eta)\)
in the other base take a fixed representative there with values
in \(\eta\) on an ordinal support below \(\delta\). Take a small extension on the first side containing it.
By \lem{twice} it is fixed there, and \(S\) is still canonical.
Thus membership of the represented ordinal in the moved \(S\)
has a club verdict. Transfer it and reflect to the second base.
Every position below the moved bound is tested this way. Hence
the image of \(S\) is fixed there too. This proves equality of
the canonical algebras in both directions. On each common algebra
the restricted club predicates agree by the mixed comparison.
Induction through the levels of \(L(C_\eta)[F_\eta]\) uses only
tests in the common part, since each carrier lies in \(E\).
The predicates agree there as well. We have proved
\begin{equation}\label{literal}
                  \Ber^M=\Ber^{V'}=\Ber^W,\qquad N^W=D .
\end{equation}

One further consequence will be useful. The representative
property holds at cofinally many common cuts for \(W\).
Cross a fixed \(W\)-representative to the \(V'\)-side, replace
it there by a canonical one of its value using \lem{reps} and
small proper distributive preservation, and reflect the two weak
club inequalities back to \(W\). The replacement is in \(D\) by
\eqref{literal}, so both graphs are available for reflection.

\section{Definitions, games and measures on the pair}\label{pair}

\subsection{Descending definitions and resolving referee strategies}\label{descent}

There are two tasks. First we show that every payoff under
consideration has a definition in \(D\) using the same parameters.
Then we turn the winning instructions in \(D\) into an ordinary
strategy in each exterior. For this argument we need the following
facts from the construction. The canonical model in each exterior
has domain \(D\), every countable list of its elements is in \(D\),
and definitions can be tested in elementary ranks obtained by
homogeneous forcing.

Let \(Z=M\) or \(W\). For \(x\in D\) and \(A\in Z\) contained in
a fixed set of \(D\), we claim
\begin{equation}\label{capture}
           A\in\OD^Z(x)\quad\Longleftrightarrow\quad
                           A\in D\text{ and }A\in\OD^D(x).
\end{equation}
Include the version with no \(x\). For the right-to-left implication
relativize to the definable canonical model. For the converse fix
a defining formula with its parameters. Choose a reflecting cut
above them and above a rank \(V_\tau^D\) containing all potential
members. At that cut a bounded prefix computes the elementary
rank of the restoration. Test each \(y\in V_\tau^D\) for membership
in the unique object satisfying the definition in that rank.
The prefix forcing decides this test at the top by weak homogeneity.
Its definition, the rank bound and the name for the rank use
only ordinals over the starting model, by the parameter-free
recursion. Separation on the entire \(V_\tau^D\) recovers \(A\)
without using the bounding set as a parameter.

For \(W=E[H]\) this first calculation is over \(E\). For each
checked \(y\) apply the leading forcing relation to the resulting
test with its checked parameters. Isomorphic stronger cones give
the same extension, so two conditions cannot force opposite
answers. Equivalently ask whether some condition forces membership.
The leading order is definable over \(D\), proving \eqref{capture}.
The cuts used here are external choices of ordinals. The translation
uses one fixed formula at a time.

The same reasoning applies to finite tuples, including parameters
drawn from any prescribed \(T\in D\). For a hereditarily ordinal
definable set, order the transitive closure with the set adjoined
by least definition codes (rank, formula and finite ordinal tuple).
Code its pointed membership relation by a set of ordinals.
By \eqref{capture} this code is ordinal definable in \(D\). Its
well-founded collapse is absolute, and all entries are definable
by their indices. Conversely relativize definitions of each member
of the transitive closure to \(D\). This proves both \(\HOD\)
equalities on the pair. The same proof works with a fixed additional
parameter in the hereditary definition.

For \(X\in D\) use the common play space \((X^\omega)^D\) as
the bounding set in \eqref{capture}. Each payoff is a subset of
this space. This proves \eqref{equation} for \(D,M,W\).
For any payoff in \(D\) on nonempty \(X\), take the winning
referee instructions of~\cite[Proposition~16.3]{V3} and resolve
their requests using a wellordering in \(Z\).
The possible states and answers of the instructions are bounded
by a set in \(D\). Every resulting transcript in \(Z\) is therefore
a list in \(D\), so the strategy wins. Two opposite ordinary
strategies would give contradictory results on the play they
generate. This proves the equivalence for each player.

In fact, if \(X\) and the payoff are both definable from the
allowed parameters in \(D\), one winning referee code is definable
with those parameters in all the worlds. Choose the least rank
containing a winning program for that player. At the player's first
turn ask for a pair consisting of such a program in this rank and
a legal answer to its first request at the actual position. For II
this position already includes I's opening. Retain the program and
follow its instructions. The disjoint union of the state spaces, tagged
by the program, and the transition rules are definable from the
rank, game and player. This gives a code in \(D\). Relativization
transfers the definition. This argument applies in particular
on ordinal alphabets. Resolving the answers can give different
ordinary strategies.

The parameter argument has a useful uniform reading. Fix any
collection of allowed parameters containing the ordinals and
otherwise consisting only of elements of \(D\). The collection
itself need not be an element of \(D\). A definition uses just a
finite tuple, and this tuple belongs to \(D\). Apply the argument
to its entries and then take the union over finite tuples. Thus
the comparison holds also under this convention, without allowing
the collection itself as a predicate.

\subsection{Many measures with two prescribed invariants}

We verify clause (v) for \(M,W\). The argument for \(M\) is
\cite[Theorem~G]{V3}. We explain exactly why the pattern argument
works again for \(W\). Fix a measurable \(\rho\) in \(W\).
It is above \(\gamma=\omega_2^W\), the initial row bound for the
restoration over \(E\). Take the first stage \(b\) with
\(r_b\ge\rho\). It has equality. A successor jumping over \(\rho\)
would have a column listing \(\rho\) in fewer than \(\rho\) rows.
At a limit the supremum is at most \(\rho\), already a regular
cardinal in that prefix since failure would persist. If the
supremum is smaller, even its cardinal successor there is at most
\(\rho\). This proves the assertion in all cases.

Column \(1\) of the next matrix is binary. Filling gaps gives
a dense factorization into the remaining matrix and the tree
\(2^{<\rho}\) ordered by extension. Let \(B\) be the model after
the remaining matrix and \(x\) the binary branch. There are no
new shorter sequences from the matrix, so the tree is unchanged.
All subsets of \(\rho\) in \(W\) are in \(B[x]\), by the next
row bound and appearance. In \(B\) fix the canonical ordinal pairing
\(d:\rho^2\to\rho\), so that the subsequent change of branch
fixes \(d\). Write \(A_i(x)=\{\xi:x(d(i,\xi))=1\}\).

Let \(\mathcal F\) be a nonempty family of uniform ultrafilters
on \(\rho\) in \(W\) defined from parameters in \(E\).
Given a member with pattern \(y=\{i:A_i(x)\in U\}\) and any
desired \(z\subseteq\rho\), choose tree names \(\dot y,\dot z\)
in \(B\). Choose an elementary cut above the parameters, these
tree names and their names at the earlier stages. At this cut the
assertion that some member
has pattern \(\dot y_x\) is forced by an initial condition through
the binary stage. Indeed take a condition by the truth lemma and
drop its later coordinates by relative homogeneity, keeping the
tree name and the rule computing the tests from the branch.

Choose a stem along \(x\) extending the binary restriction.
Recursively map nodes \(t\) to \(t'\) of the same length. Above
the stem length, at position \(d(i,\xi)\) interchange the two
successors exactly when \(t\) decides \(\dot z(i)\), \(t'\)
decides \(\dot y(i)\), and the decisions differ. Take unions at
limits. Interchanging the two names gives the inverse. On the
resulting branch \(x'\), for each fixed \(i\) eventually
\[
 x'(d(i,\xi))=x(d(i,\xi))\oplus z(i)\oplus\dot y_{x'}(i).
\]
Indeed along each branch the relevant decision is eventually made,
and the inverse image of the exceptional initial segment has size
less than \(\rho\). The lifting lemma of \cite[Lemma~20.4]{V3}
applies over \(E\). The change fixes the earlier filter and the
other columns, and translates later graph names recursively, fixing
the support rule. Both generics yield the same rank extension.
The initial condition still holds, so some \(U'\in\mathcal F\)
has pattern \(\dot y_{x'}\) on the changed tests. Uniformity ignores
the small exceptions. On the original tests its pattern is exactly
\(z\). Thus the pattern map is onto, and choice in \(W\) gives
a section. The check of the initial bound is indispensable here.

For \(Z=M,W\) and a normal \(U\) on a measurable \(\rho\) of \(Z\),
its trace on \(C_\rho=\pow(\rho)^D\) is countably complete on that
algebra, by list closure. Apply the Martin--Woodin argument in the form of
\cite[Proposition~3.1]{BIMT} in
\(Z\) to obtain \(\Tr_D(U)\in N^Z=D\). Tails, intersections of
shorter internal sequences and diagonal intersections of internal
\(\rho\)-sequences give normality there. In particular the trace
ground has remained \(D\) even on the side whose tail starts in
\(E\). The full family \eqref{fiber} is definable from
\(C_\rho,T,\rho,a\) by \cite[Lemma~20.5]{V3}. These parameters
are in \(D\). The pattern argument gives the required internal
injection of \(\pow(\rho)^Z\). Equal ranks preclude Mitchell
comparison, and \cite[Lemma~20.6]{V3} orients every internally
comparable distinct pair of normal measures in the Mitchell order.
Finally extendibles give measurables by deriving a measure at the
critical point. Thus these failures of comparison occur in each
exterior.

\section{Restoring CH over the non-CH world}\label{selected}

\subsection{Choosing the coding point}

Apply \cite[Theorems~23.1 and 23.4]{V3} with \(B=W\).
The hypotheses are external countability, transitivity, \(\ZFC\)
and internally unbounded extendibles. All have been proved for
this particular \(E[H]\). The stronger conclusion of Theorem~23.4
requires a choice in the construction of Theorem~23.1. We describe
it since it determines which exceptions must be ruled out.

Force first with countable partial functions from \(\kappa\) to
\(\gamma\), stronger by extension. Write \(N=W[J]\). The union
maps \(\kappa\) onto \(\gamma\) by density. Unions give countable
closure, and permuting the domain gives weak homogeneity. Thus
\(N\) satisfies CH without new reals. The forcing has size
\(\gamma\) in \(W\), since \(\gamma\) is its continuum.

A ground of a universe is an inner model of \(\ZFC\) of which it
is a set-forcing extension, allowing trivial forcing. Here the
intersection of the grounds, called the mantle, is itself a ground
by Usuba's theorem~\cite[Theorem~1.3]{Usuba} in the presence of
an extendible. Let \(K\) be the mantle of \(W\). It is also the
mantle of every set extension \(Y\) of \(W\). Indeed \(Y\) still
has sufficiently high extendibles. The ground \(K\) of \(W\)
is a ground of \(Y\) by composition. The mantle of \(Y\) is
therefore contained in \(K\) and is itself a ground of \(Y\).
Since it lies inside \(W\), the intermediate model theorem
\cite[Fact~11]{FHR} makes it a ground of \(W\). Hence it contains
\(K\). In particular \(W\) and \(N\) have the same mantle.

After choosing \(J\), take an infinite ordinal \(\beta\) large
enough to code the generics presenting \(W\) and \(N\) over \(K\)
by subsets of \(\beta\), using enumerations of their orders in
\(K\). We need the following recovery property twice. For
\(B=W\) and for \(B=N\), in \emph{every} set extension of \(B\),
\[
  Z\text{ a ground},\quad \pow(\beta)^B\in Z
                 \quad\Longrightarrow\quad B\subseteq Z .
\]
Indeed every such \(Z\) contains \(K\), and by transitivity it
contains the subset coding the generic for \(B\). Decoding and
valuation in \(Z\) give all of \(B\). This proves both bounds
required in \cite[\texttt{Threshold}, \texttt{ChoiceData}]{Formal}.

In \(W\) encode \(\pow(\beta)^W\) by the order \(I\)
of~\cite[\S23.1]{V3}. Use the copy definable from \(\beta\),
with vertices \((0,\xi)\), \((1,S)\) and \((2,(S,\zeta))\)
for the three kinds of indices below. Start with a chain of markers of type
\(\beta+\omega\). Add mutually incomparable minimal vertices
\(a_S\) for \(S\in\pow(\beta)^W\), incomparable with the markers.
For each \(\zeta\in S\), add a maximal vertex \(e_{S,\zeta}\)
whose strict predecessors are \(a_S\) and the markers through
\(\zeta\). Exactly the markers admit two successive strict increases.
For each minimal vertex outside the chain, collect the largest
marker index below each of its strict successors. This recovers
\(S\), even when \(S=\varnothing\).

In \(W\) choose \(\eta\) bounding \(\beta+\omega\), the size of
\(I\) and the size of the first forcing. Let \(\mu\) be the
\emph{first strongly inaccessible above \(\eta\)} in \(W\).
It remains first in \(N\) by small forcing and downward absoluteness
of inaccessibility to a choice ground. Over \(N\) use the forcing
of \cite[Lemma~23.2]{V3} for \(I,\mu\), with generic \(L\), and
put \(C=N[L]\). This order is \(<\mu\)-closed, has isomorphic
cones and size at most \((2^\mu)^N\). The lemma recovers a copy
of \(I\) from the degrees of subsets of \(\mu\) over \(N\).
For \(x,y\subseteq\mu\) put \(x\preceq y\) if every ground of
\(C\) containing \(N\) and having \(y\) as a member also has
\(x\) as a member. Reversing the resulting degree order gives
the lattice of filters of the lower-set lattice of \(I\),
including the improper filter for the ground degree.
The compact elements are exactly the principal filters, since
directed joins are unions and every filter is the directed union
of its principal subfilters. Reversing the order on these compact
elements recovers the lower-set lattice. Its
completely join-irreducible nonzero lower sets recover the vertices.

To see that this recovery is available in \(C\), first intersect
its grounds containing \(\pow(\beta)^C\) as an element.
The result is \(N\). This power set is unchanged at the second
step, so the recovery property for \(N\) applies and \(N\)
itself is among the grounds intersected. Uniform definability
of grounds~\cite[Theorem~12]{FHR} lets us perform the degree
calculation and recover \(I\) up to isomorphism, hence the actual
family \(\pow(\beta)^W\). Intersect the grounds containing this
family as an element. The recovery property for \(W\) gives
\(W\) itself. Thus \(W\) is definable from ordinals in \(C\).
The choices of bounds were made for the indicated two steps.
We require no uniform choice before \(J\).

\subsection{Games and the third canonical structure}\label{thirdgames}

Recall \(W\subseteq N=W[J]\subseteq C=N[L]\). The first forcing
adds the enumeration and the second makes \(W\) definable from
ordinals. Both are countably closed. In particular every descending
sequence of conditions along a play has a lower bound.

Both steps preserve sufficiently high extendibles by lifting with
the same generic. Both are proper and countably distributive, so
\cite[2.25]{BIMT} preserves the canonical algebras. A club witness
persists by list agreement and a stationary complement persists
by properness. Induction on the canonical levels gives
\(\Ber^C=\Ber^W\). The continuum in \(C\) is \(\kappa\), and the
extension of \(W\) is strict since CH changes. Furthermore
\(C\nsubseteq M\) since \(W\nsubseteq M\). All models are
externally countable.

For any set of allowed parameters \(T\in W\), definitions from
ordinals and finitely many members of \(T\) transfer up by
relativization to \(W\). A subset of an old set defined in \(C\)
from these parameters descends by deciding membership on a
bounding old rank, first with the second forcing and then with
the first. The second order is definable in \(N\) from \(\mu,I\),
and \(I\) is definable in \(W\) from \(\beta\). The two top
decisions therefore use no additional nonordinal parameters.
As in \sect{pair}, this gives equality of \(\HOD\) and of
\(\HOD(s)\) for each countable ordinal sequence \(s\).
Compose with \eqref{capture} for \(T\in D\). This proves
\eqref{equation} and carries the common referee code into \(C\).

For an arbitrary old game, a winning strategy remains winning
since there are no new plays. Conversely at either step take a
name for a winning strategy and a condition forcing the win.
In the ground, label compatible finite histories by descending
conditions, keeping the condition on the opponent's turn and
strengthening to decide the named response on one's own turn.
Ground choice permits all these decisions. For each resulting play, countable closure gives a lower bound
forcing that play to follow the named strategy. The bound may
depend on the play.
Membership in the old payoff is fixed, so the simulated strategy
wins in the ground. This proves Theorem~A(iv) except for existence.
In \(W\) enumerate the strategies of both players on \(\omega\)
in length continuum. For each strategy choose a fresh compatible
play losing for that strategy, putting the play in the payoff
exactly when the strategy is for II. At every stage there are
continuum many compatible plays and fewer than continuum have
been used. The resulting payoff is undetermined, and remains so
in \(C\). It is outside \(D\), hence outside \(M\) by \eqref{meet},
and cannot be definable from ordinals and any fixed \(D\)-parameter
in either \(W\) or \(C\). This finishes Theorem~A. The first four clauses of
Theorem~B now hold for \(C\) as well, by the same resolution
of referee instructions. For the last clause we follow the
measures individually.

\subsection{Tracing each measure}\label{measures}

\begin{proof}[Proof of Theorem~C and completion of Theorem~B]
We use the L\'evy--Solovay small-forcing argument~\cite{LS}
in the form of
\cite[Theorem~23.4]{V3}. At a strongly inaccessible \(\rho\)
above the size \(\theta\) of a forcing in a choice ground, take a
copy in \(V_\rho\). A normal ultrapower lifts through the very same
generic. For a name for a subset of \(\rho\), partition the indices
by their Boolean membership values. There are at most
\(2^\theta<\rho\) cells, so the old measure concentrates on one.
This proves that the lift is generated by the old measure and is
its unique normal extension. Conversely, for a name for a new normal
measure group the old subsets by the Boolean value of membership
in the name. Choose one old representative for each value. The
sides of the representatives chosen by the new measure have
nonempty intersection by completeness. A point in the intersection
recovers its entire restriction by the ground rule testing that
point in the representatives. The restriction is normal by testing
ground sequences.

For a single small step \(B\subseteq B[h]\), let \(U,V\) be
normal measures on \(\rho\) in \(B\) and put \(P=\operatorname{Ult}(B,V)\).
The lifted target is
\[
              \operatorname{Ult}(B[h],V^+)=P[h].
\]
Indeed a target name has the form \(j_V(f)(\rho)\) with name
values almost everywhere, and pointwise evaluation represents
its value. The lifted map agrees with \(j_V\) on \(B\) and fixes
the generic. Every old subset \(X\) of \(\rho\) belongs to \(P\)
since \(X=j_V(X)\cap\rho\). Likewise \(P[h]\) contains all
subsets of \(\rho\) in \(B[h]\). If \(U\in P\), generating its
extension in \(P[h]\) therefore gives \(U^+\). Conversely, if
\(U^+\in P[h]\), that target sees a normal measure on its full
power set of \(\rho\). Apply the restriction argument inside
\(P\subseteq P[h]\). It gives
\[
       U^+\cap\pow(\rho)^P=U^+\cap\pow(\rho)^B=U\in P .
\]
Thus \(U\triangleleft V\) if and only if \(U^+\triangleleft V^+\).
Ranks agree by well-founded recursion. Counting
names by subsets of \(\theta\times\rho\) and the chain condition
preserve \(2^\rho\) and all cardinals at least \(\rho\).

This handles all possible measurables at the first step since
inaccessibility descends and the first forcing has size the old
continuum. At the second step \(V_\mu^C=V_\mu^N\) by closure
and induction using inaccessibility. Below \(\mu\) this preserves
the measures, the local test for Mitchell membership
\cite[Lemma~20.5]{V3}, and all their families and enumerations.
None of \(W,N,C\) regards \(\mu\) as measurable, so none
carries a normal measure on \(\mu\). Indeed a measurable
is a limit of inaccessibles by reflection in its normal ultrapower,
and any intervening inaccessible would descend to \(W\).
Above \(\mu\) any possible measurable is inaccessible in \(N\),
hence above \((2^\mu)^N\). Apply the small-forcing argument again.

Generation is transitive across the two steps, so the composite
is \(U\mapsto U^+\) of Theorem~C. It is a set map in \(C\)
by separation and replacement on the old family. Its inverse
is restriction to the old power set. Since \(\pow(\rho)^D\)
is old, corresponding measures agree on it. Surjectivity and
rank reflection give equivalence of realization for each pair
\(T,a\), and the image of the entire old fiber is precisely the
entire new one.

Set \(\nu=(2^\rho)^W\), \(\xi=|\Fib_W(\rho,T,a)|^W\) for a
realized pair. The injection of \sect{pair} gives
\(\rho\le\nu\le\xi\). Thus at each small step the old listing
of the fiber still has a cardinal domain, and below the coding
point the second step preserves that listing and cardinal.
Composing with the bijection gives exactly size \(\xi\) in \(C\).
This proves Theorem~C. Clause (v) for \(C\) follows by the lower
bound and the equal-rank comparison argument inside \(C\).
The other clauses follow from Theorem~A, the referee argument
and the single common \(D\) of \eqref{literal}.
\end{proof}

\section{Forcing axioms in the non-CH world}\label{transfer}

The key to Theorem~D is \prop{return}. Suppose a forcing extension
of \(W\) supplies a directed list meeting the requirements of
\sect{display}, yet \(W\) has no such list. We encode this
discrepancy in a sentence about the extension's canonical model.
Generic invariance carries the sentence to the canonical model
of the auxiliary universe \(V\). There we use \(\MM\) in \(V\)
to obtain a contradiction. Only the sentence travels between the
two canonical models.

The proof of Theorem~D then proceeds in the order (i), (iii),
(ii). Returning a list gives a filter. Applying the filter assertion
to a forcing of countable chains gives reflection. Reflection in
turn gives saturation and semiproperness.

\subsection{Two facts about canonical models in extensions}

We record the comparison facts used in the proof. Call a forcing
over \(B\) sample preserving here if it forces
\((\ct X)^B\) stationary on \(\ct X\) for every \(X\in B\).
This asks only about the entire old domain.

\begin{lemma}\label{comparisonfacts}
Let \(B=M\) or \(W\), and let \(Y\) be a set extension.
\begin{enumerate}
\item Each set of \(Y\) belongs to some \(N^Y[k]\subseteq Y\),
where \(k\in Y\) is set generic over \(N^Y\).
\item For sample preserving forcing there is an elementary map
\(\pi:\Ber^B\to\Ber^Y\) fixing old canonical ordinal predicates
and with \(\pi\res X\in Y\) for every \(X\in N^B\).
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) we use the local extension invariance lemma
\cite[\texttt{Sim.PhiForcing}, \texttt{Sim.PhiPair}]{Formal}.
Here is its application and the reason for the exterior quantifier.
Write \(\Phi(B)\) for the assertion in (i) at \(B\) itself.
It holds by bounded appearance, composing the leading set forcing
with a bounded tail in the case of \(W\). The order of the second
forcing may be pulled back to the set of possible subnames of its
carrier, sending inactive names to a default element. The pullback
preserves the extension by evaluation.

For the invariance argument, if two nested exteriors have the same
canonical model and every object above lies in a set-generic
extension of the lower one inside the upper, \(\Phi\) ascends by
capturing a name together with its forcing and composing. For
descent, given a lower object, code a transitive set containing
it by a relation on an ordinal in the lower world. In a local
extension containing this code take the intermediate extension
generated by the code. The intermediate forcing construction for
this use in \(\ZF\) is given in \cite[\texttt{Sim.PhiTower} and
its local extension lemmas]{Formal}. It uses the Boolean values
of the membership bits and closes under complements and set joins.
Their generic truth values are reconstructed recursively from the
bits, since a generic meeting a ground join meets a summand.
The resulting generic is in the lower world. Well-founded collapse
recovers the object. Apply this argument between a tower target and
the tower extension using \cite[2.19, 2.31]{BIMT}, and between
each side and the common further extension of \cite[2.32]{BIMT}.
Elementarity of the tower embedding transfers the exterior sentence
to the target. Absorption in a sufficiently high collapse now gives
(i) for \(Y\).

For (ii), first take the common heights given by
\cite[\texttt{Sim.TailHeights}]{Formal}. The expanded comparison
theorem \cite[\texttt{Sim.CanonicalComparison}]{Formal} then gives
the map and its set restrictions by ordinal predicate agreement.
It requires a rich exterior with cofinally many heights
of bounded canonical representation, an order with stationary
old samples on every support in every generic extension, and the
given generic. We verified the height hypothesis for \(M\) in
\lem{reps} and for \(W\) after \eqref{literal}. Its conclusion
is agreement of expanded truth with each finite tuple of old
canonical ordinal predicates unchanged, including their membership
in the new canonical algebra.

We detail how the comparison works. The ordinal alignment lemma
of \cite[\texttt{Sim.AllGenerics}]{Formal} compares the two tower
actions on smaller ordinals at a sufficiently high common cut.
It suffices to arrange a lift through one generic below each
condition. Stationarity of the old samples gives an ordinary
master on a countable elementary sample containing the prescribed
condition and the forcing data. Indeed in the extension take an
old sample closed under the operations selecting hits of old
dense sets in the generic. The resulting statement about the
trace is forced by some condition. Requiring all ground Skolem
operations as well gives stationary many such samples. Use them
as a tower condition.

There is a difficulty when forcing adds countable samples. The
old representative need have no value at a new sample. For each
ground label extend its canonical representative to the new
samples on the same support, using
\cite[\texttt{CertifiedProbe}, \texttt{RecoverPair},
\texttt{LiftPositions}]{Formal}. These extensions agree with
the old graphs on old samples and preserve the strict club
comparisons between ground labels. Thus in each new tower outcome
the extension at position \(\alpha\) has value at least \(\alpha\),
by induction. A new fixed representative of \(\alpha\) is therefore
weakly below this extension on a club. The lifted seed respects
the new clubs, and at that seed the extended graph still gives
the old value \(\alpha\). This gives the upper bound. A drop to
an earlier value would give two strictly ordered representatives
with the same lifted value, by induction at the earlier position.
Apply this also at the constant upper bound
\cite[\texttt{LiftLower}, \texttt{OrdinaryForward},
\texttt{ExactAtSeed}]{Formal}.

The relation saying that some canonical subset of \(\eta\) separates
two given positions in the tower image is expressible in the
expanded model from ordinal parameters. Indeed on the bounded
canonical functions form the strict club comparison using the
trace of the club filter, pulling supports back along a canonical
surjection. The minimum possible tower value is the rank in this
strict relation. To see this, a strict predecessor is smaller
in every outcome, and each smaller ordinal has a fixed representative.
The least elements for weak club comparison among functions of
rank at least \(\alpha\) are exactly the fixed representatives
at \(\alpha\). Test membership at these representatives by the
same club predicate. Agreement for ordinal parameters follows by
going to a higher cut, using alignment there and the homogeneous
collapse comparison \cite[\texttt{Sim.OrdinalTruth}]{Formal}.

Consequently, at a lifted seed, two positions distinguished by
the image of an old canonical \(S\subseteq\eta\) are distinguished
by the image of some new canonical predicate. The pointwise image
of the set of all new canonical predicates on \(\eta\) is countable
in the lifted target, by enumerating this bounded set on an ordinal
below the cut and taking its pointwise seed. Hence by elementarity
a countable family of new canonical predicates determines \(S\)
in the extension. Its realized patterns are countable as in
\sect{choice}. A list of the determining sets and the selected
patterns belongs to the new canonical model by list closure, giving
\(S\) there. The seed calculation now applies to \(S\) itself.
For a contrary verdict in the given extension take one condition
forcing both the availability of representatives at this cut and
that contrary verdict. Choose the lifted outcome through this
condition \cite[\texttt{DenseMatches}, \texttt{CanonicalBits}]{Formal}.
The lifted outcome contradicts the verdict. We use supply at
this cut only in the chosen outcome.
The higher-cut argument with the fixed images gives expanded
agreement with these parameters.

Finally every canonical object has a definition over the expanded
model from an ordinal predicate \cite[Lemma~2.6 and its proof]{BIMT}.
Interpret the same definitions in the new structure. Substitution in
a finite tuple proves independence of the descriptions and
elementarity. To obtain the restriction graph on \(X\), take
a canonical surjection \(f:I\to X\cup\{\varnothing\}\) from a set
of ordinal predicates. In \(Y\) the pairs on the graph are exactly
\((f(i),\pi(f)(i))\) for \(i\in I\) with \(f(i)\in X\), since
each \(i\) is fixed. This uses no equality \(I=\pi(I)\).
\end{proof}

\subsection{Recognizing stationarity from inside}

First replace a presenting preorder by its separative modification.
Here \(q\) extends \(p\) if every original extension of \(q\) is
compatible with \(p\). This preserves the forcing extension.
Use this order for both moves and bounds in the following game
below a proposed opening, in which
the two players descend, I first. The first violation loses, and
II wins a legal play if the moves have a common lower bound.
Call the opening good if II has winning referee instructions.

\begin{lemma}\label{good}
In (i) of \lem{comparisonfacts} one can arrange that \(k\)
contains a good opening. In a choice exterior with the same
countable lists of ground elements, a good cone is countably
distributive and SSP.
\end{lemma}
\begin{proof}
Suppose I has winning instructions below some member of the
generic. The set of possible first moves, allowing all answers,
cannot meet the generic. Otherwise play so that I remains in it.
After a move \(p\) of I in the generic, the possible next replies
of I to legal moves of II are dense below \(p\), unless a reply
is illegal. The latter would already contradict winning. Choose a
reply in the generic and its preceding move and referee answer.
Dependent choice in the exterior suffices. The entire play is an
old list, so its range is a ground set \(A\) contained in the generic.
Conditions separatively below every member of \(A\) or incompatible
with some member of \(A\) are dense. The generic can meet only the
first alternative, giving a common lower bound, a contradiction.

To obtain a good opening, for each
bad opening consider the ground set of possible first moves, taking
the union over winning programs (by separation on the order).
The generic misses the whole union, since containing a first
move puts the opening in the generic as well.
If bad openings were dense below a generic condition with no good
extension, the union of their first moves there would be dense,
impossible. Thus good openings are dense along the generic, and
the generic meets them by the dense alternative. Here we used
\(\TA\) in the canonical model, transferred by invariance.

The instructions remain winning by agreement of lists. Use choice
to resolve them to an ordinary strategy. Play against it to meet
a countable list of dense requests and take a lower bound. For a
name for a club in \(\omega_1\) and a stationary set \(S\), take a
countable elementary hull closed under the strategy with trace
\(\alpha\in S\), containing the data and a prescribed condition.
Play inside the hull requiring successively points of the club
cofinal in \(\alpha\). The bound forces \(\alpha\) into the club.
\end{proof}

In a local extension use the following first-order test on
\(S\subseteq\lambda\). No condition below a good opening of a set
order forces a club of \(\lambda\) disjoint from \(S\).
We use two implications.
\begin{enumerate}
\item If \(S\) is stationary in the exterior, it passes the test
inside a local extension. Indeed every exterior \(\omega\)-sequence
of members of a fixed local set is local. In the exterior choose
names for the entries from a bounded set of names in the canonical
ground. The sequence of names belongs to that ground by countable
closure. Evaluating at the local filter recovers the sequence.
Thus an internal counterexample could be realized by SSP forcing
over the exterior, by \lem{good}.
\item Conversely, take \(J_0\) in \(V\) and a \(V\)-generic \(k\)
on a good cone from \(J_0\). If \(S\) passes in \(J_0[k]\) then
it is stationary in \(V[k]\). For a contrary club first capture
its \(V\)-name in a local \(J_0[l]\) with a good opening by
\lem{comparisonfacts} and \lem{good}. Since \(l\in V\), \(k\)
is generic also over that local extension. Interchanging \(k,l\)
puts the club in \(J_0[k][l]\), with \(l\) generic over \(J_0[k]\).
Its opening is still good by list agreement. The truth lemma
contradicts the test.
\end{enumerate}

\subsection{Returning a directed list}\label{display}

For a preorder \(P\), take rows \(D_i\subseteq P\) and
\(F_i\subseteq\kappa\times P\) for \(i<\kappa\).
Call a list of length \(\kappa\)
a solution if its range is directed, meets every \(D_i\) and
has stationary readings of all \(F_i\). Rows here need not be dense.

\begin{proposition}\label{return}
Let \(P\) in \(W\) be SSP and force stationarity of old samples
on every old domain. If the rows in \(W\) have a solution in some
\(P\)-extension of \(W\), they have a solution in \(W\).
\end{proposition}
\begin{proof}
Suppose there is a solution in \(Y=W[u]\) and none in \(W\).

\phead{Recording the denial}
Place the order and rows together in a bounded \(E[H_b]\).
A solution there would remain one in \(W\) by agreement on
\(\pow(\kappa)\). Take \(q\in H_b\) forcing absence of a solution
over \(E\) for the chosen names. Denote this bounded forcing by
\(Q\). It preserves \(\pow(\kappa)\) and every directed list
of length at most \(\kappa\) has a lower bound by \sect{mixed}.
Choose \(D\)-names for this data and a condition \(p\in g\)
forcing all these facts, including the denial by \(q\).
Use a set of possible \(Q\)-names for members of the testing
order, taken from the name of its carrier.

\phead{Recording the affirmative decisions}
Each displayed entry in \(Y\) belongs to the old \(P\). Choose
one of the possible names evaluating to it under \(H_b\). For each
domain assertion, each required comparison with a listed common
refinement, each request hit and each positive reading, select
a condition of \(H_b\) below \(q\) certifying that fact. This is
possible by the truth lemma applied separately to the old facts.
Close these conditions and \(q\) under chosen common refinements
in \(H_b\) for countably many rounds. There are at most \(\kappa\)
of them. All names and conditions used are elements of \(E\).
In \(W\) one can prepare \(D\)-names for the whole sets of
candidates before the list in \(Y\) is selected, by choice and
rank bounding. Include the original name of \(q\).

This leaves two lists of labels in a single old set \(L\) of
\(D\)-names, one for the directed conditions and one for the
nonempty list of possible entries. Every fact about their
interpretations in \(E\) is forced by some individual member
of \(g\). Record the seven relations in \(D\) given by these
positive forcing decisions. The first three say that a label
denotes a \(Q\)-condition, a possible entry name, or that two
conditions are ordered. The remaining four say that a condition
below \(q\) certifies an entry, a refinement, a request hit, or
a positive bit. In the last relation both indices are included.
Each relation is a set by separation, using the two set forcing
relations in succession. An assertion is witnessed when its row
has a deciding member in a specified subset \(K\) of the leading
order. For example, two edges witnessing that the same label
refines two others may be decided by different members of \(K\).
No simultaneous decision of the rows is required.

\phead{Transport to the auxiliary canonical model}
Apply \lem{comparisonfacts}(ii) to the old data. The map fixes
\(\kappa\) as a canonical set of ordinals. It fixes each leading
condition via its hereditarily countable code. Thus the image of
the old carrier contains each old condition, even if the carrier
itself changes. Set restrictions of the map transport the two
lists of labels in \(Y\). The old \(g\) supplies the deciding
conditions without any need for genericity over the new model.
The common-mark assertion of \sect{actualfilter} persists in \(Y\).
The iterations are witnessed by transitive records of the steps,
evaluation graphs and direct limits. Negative ideal decisions have
club witnesses and the positive ones persist by SSP. The existence
of the plain member is a test inside its fixed countable model.

For precision, the sentence we now transfer over the canonical
model asserts existence of the following sets.
\begin{enumerate}
\item There are leading names and a condition forcing the bounded
problem just described, including the directed bounds, preservation
of the power set, and denial. Write \(A\) for the leading
carrier computed in this canonical model, \(p\) for the leading
condition and \(\lambda\) for its first uncountable ordinal.
The seven relations are the forcing tables on a set \(L\) of
candidate labels.
\item Below a good opening of some set order, a condition forces
the existence of \(K\) and two lists \(f_0,f_1\) satisfying
\[
   \ck p\in K\subseteq\ck A,\qquad
   f_0,f_1:\ck\lambda\longrightarrow\ck L .
\]
Pad by repetitions when necessary. Require the stated witnesses
in \(K\) for both lists. The first
contains the denying label and has its own directedness witnesses.
The second lists the proposed solution. For each entry, required
refinement, request hit and recorded positive bit, some condition
on the first list certifies that fact.
The positive index sets for its stationary readings pass the test
preceding this proposition.
\item In that extension a transitive record witnesses a plain
member of \(K\) and correct iterations of all members to one mark.
Require club witnesses for the negative terminal tests and the same
internal stationarity test for all recorded positives.
\end{enumerate}
The checked carrier in (ii) guarantees conditionhood. A single
iteration in (iii) could not certify iterability for all external
continuations. The record includes the actual models and maps, checks
the generic intersections with the dense sets of each source,
and checks the quotient and direct limit diagrams. The negative
tests cover every element of the final ideal and the positives
cover every subset of the index ordinal in the last model off
that ideal. These are bounded verifications once the records and
club witnesses are given. This is the absolute record formulation
of \cite[\texttt{Sim.Semantic}, \texttt{Sim.Exact}]{Formal}.
The first uncountable and the leading order are defined internally.
Thus existential closure gives a parameter-free sentence.

To see the sentence in \(N^Y\), capture the two transported lists,
\(g\), all bounded witnesses and the mark record together by
\lem{comparisonfacts}(i) and \lem{good}. The first stationarity
implication gives the internal tests. Use the truth lemma below
the good opening. By invariance and \eqref{literal} the sentence
holds in \(J_0\). Realize its good cone over \(V\) through the
deciding condition. The second stationarity implication makes
all the required positive sets genuinely stationary there.
The ordinal of indices at this end is \(\lambda=\omega_1^V\).

\phead{Reflecting the records in \(V\)}
We detail this step because the name labels can have arbitrarily
high rank. Keep the leading carrier and order, the condition,
the denying label, the label domain, the index ordinal and the
seven tables as ground parameters. In the SSP extension of \(V\)
the assertion about \(K\),
the two lists and the transitive record now uses ordinary
stationarity. Choose a sufficiently high inaccessible rank \(R\)
in \(V\) containing the parameters, the forcing, and names for
the witnesses. The rank extension computes stationarity correctly
since all subsets of \(\lambda\) have names given by positive tables.
Work below a condition forcing the assertion over \(R\).

A decision table for a ground value is a maximal antichain with a value
in \(R\) assigned to each member. Begin with constants for the
parameters, the forcing and all ordinals through \(\lambda\).
Close in countably many rounds under Skolem functions of \(R\),
taking antichains deciding their arguments. Also for each decision table
choose a deciding maximal antichain whose members belong to the
decided value whenever it is a dense open set, and use those
members as the values of a new decision table. This is possible by deciding and then
refining. There are at most \(\lambda\) decision tables. For each require
the dense set of decisions and one stationary name. The latter
interprets the decided ground value as a forcing name and takes
its value if stationary in \(\lambda\), taking \(\lambda\) otherwise.
The positive table consists of conditions deciding the table value
and forcing membership in that conditional value.

By \(\MM\) in \(V\) obtain a filter \(F\) meeting all these requests.
The decided ground values form \(R_0\prec R\). The extra antichains
ensure that \(F\cap R_0\) meets each dense open set of \(R_0\)
inside \(R_0\). It is directed by applying this to common refinements
or incompatibility with one of a given pair. Collapse \(R_0\)
to \(\bar R\), with inverse \(\sigma\), and the trace of \(F\) to
an actual generic \(\bar F\). The collapse fixes \(\lambda\) and
all smaller ordinals. The extension \(\bar R[\bar F]\) is stationary
correct at \(\lambda\). Indeed if a name there gives a stationary
set, some member of \(\bar F\) forces this. Take a decision table for the
uncollapsed name. Each index in the stationary \(F\)-reading
belongs to the collapsed value. Combine the reading witness, the
decision of the table value, the uncollapsed forcing condition and a
decision of that index from \(F\cap R_0\). Directedness permits
only a positive decision.

The extension adds no members to the checked carrier. Each
condition in its collapse is hereditarily countable in \(\bar R\)
and fixed by \(\sigma\), as are the countable indices. The
transitive record works unchanged in \(V\) by stationary
correctness. Apply \(\sigma\) pointwise to the two lists of
labels, without lifting it to the generic extension. Every entry belongs to
\(\bar R\) even though the lists may be new over it. Table membership
therefore gives the original table membership, with the same indices
and the same individual deciding conditions. This returns the
required data to \(V\).

\phead{Contradiction}
The common mark is plain in \(V\). The distinguished member
satisfies the empty-real test and its last iterate computes the
first uncountable correctly. Its countability witnesses for smaller
ordinals in the relative constructible section persist upwards.
Thus \(K\) is contained in the filter \(h_b\) for this returned
mark. Use the genericity and power capture of \prop{preparation}
for this \(b\). The distinguished condition is already in \(K\).
Evaluate the leading names with this one filter. Both lists of
evaluated labels belong to the intermediate model by \prop{lists},
and stationarity agrees there by power capture. The first list
has a common lower bound below the denying condition. This bound
forces that the second list gives a directed solution, since it
extends all individual certificates and the stationary readings
survive by preservation of the power set. This contradicts the
denial.
\end{proof}

\subsection{Filters, reflection and semimasters}\label{semi}

For the background to the implications below see
\cite{FMS,FJ} on reflection, saturation and semiproperness
and \cite{CF} on diagonal reflection. We establish the stated
simultaneous visit properties in the particular world \(W\).

\begin{proof}[Proof of Theorem~D(i)--(iii)]
\phead{From lists to filters, (i)}
For the general case of (i) we use the return assertion on the
particular \(W\) constructed above. In the formal proof the
path of length one from this \(W\) uses the base order, the
generic, SSP and stationarity of old samples on every support.
The return theorem for tables applies to the four ground
parameters (the carrier, order relation, family of requests and
family of stationary tables) even before imposing
density on the requests \cite[\texttt{TransferPaths.steps}, \texttt{Sim.ArbitraryDisplay},
\texttt{Sim.Bridge}]{Formal}.
In a generic extension thin the generic filter to a list by taking
one condition per dense row and one per positive bit read, then
closing under common refinements through \(\omega\) steps. There
are at most \(\kappa\) entries. Pad by repetitions. Apply
\prop{return} and take the upward closure of the resulting range.
It is a filter and the readings can only grow. Proper forcing
preserves stationarity of the whole old domain and is SSP. Indeed
a collapse of \(\kappa\) would make \(\{\kappa\}\) a club of samples
missing that domain, and the ordinal samples form a club on
\(\ct\kappa\). Countably distributive forcing leaves every sample
old, so its SSP instances qualify as well.

\phead{Reflection, (iii)}
Cut \(T\) by \(B\), closure under \(f\), and the club
of samples with ordinal trace. Cut the \(T_i\) by the same club.
The target is still projectively stationary. Force with countable
chains of target samples closed under nonempty unions and with
strictly increasing traces in inclusion order. Use end extension
and allow the empty chain. Any prescribed countable set can be
covered by a new last sample, taking also an ordinal outside the
previous union.

Here is the preservation argument. Fix an opening and a stationary
subfamily \(S\) of the cut target. Take a countable elementary
hull \(z\) containing the data with \(a=z\cap X\in S\). Meet a
prescribed countable list of dense sets in the hull by descending
inside it, covering all of \(a\) in turn. Every chain in the hull
has union contained in \(a\) and omits an ordinal of \(z\cap\kappa\).
Append \(a\) to the union of the chains. A bounded subfamily has
its union in a previous chain and an unbounded subfamily has union
\(a\), so this gives a condition. Using dense sets deciding a
list of letters proves countable distributivity. For a club name
on \(\kappa\), also require points of the club in the hull cofinal
in \(z\cap\kappa\), by elementarity. The bound forces this trace
into the club and records an actual visit to \(S\). Taking \(S\)
to be the samples with trace in any prescribed stationary subset
proves SSP. Taking \(S=T_i\) after the cut proves forced stationarity
of each set of visiting traces.

Apply (i) with the dense requests to cover all ordinals below
\(\kappa\) and the positive tables recording actual visits.
The union of the filter is a chain whose traces strictly increase
and are unbounded in \(\kappa\). Thus its order type is exactly
\(\kappa\). Every countable subfamily is bounded and is contained
in a single condition by end extension. This gives continuity
and closure under nonempty countable unions. Its union \(Y\)
contains \(\kappa\), has size \(\kappa\), and is closed under \(f\)
since the arguments are finite. The chain is cofinal on \(\ct Y\).
The trace map on positions is continuous, strictly increasing
and cofinal, so stationarity of visiting traces gives stationarity
of visiting positions. The positions hitting any club on \(\ct Y\)
contain a club, proving stationarity of the visiting samples.

\Needspace{14\baselineskip}
\phead{Saturation, (ii)}
Take any antichain \(\mathcal B\) of stationary
subsets of \(\kappa\) modulo \(\NS_\kappa\). On
\(X=\kappa\cup\pow(\kappa)\) use as labels the members of
\(\mathcal B\) and all sets orthogonal to each of them. Let \(T\)
say that some label in the sample contains its trace as an element.
This is projectively stationary. Each stationary set meets some
label stationarily, since otherwise it is itself a label. Lift
the intersection and require the label in the sample. Apply (iii)
to obtain a club on \(Y\) contained in \(T\). For \(A\in\mathcal B\)
restrict the club to samples with trace in \(A\) and press down
the choice of witnessing label. A fixed label in \(Y\) meets \(A\)
stationarily, hence equals \(A\). Thus \(\mathcal B\subseteq Y\)
and \(|\mathcal B|\le\kappa\).

\phead{Semiproperness, (ii)}
Let \(P\) be SSP. For every \(X\supseteq\kappa\) we claim
that club many \(a\in\ct X\) have the following property. Each
\(p\in a\cap P\) has a strengthening \(q\) such that for each
table \(t\in a\) of pairs \((r,i)\in P\times\kappa\) assigning
equal values to compatible conditions, we have
\[
 (r,i)\in t\ \land\ r\text{ compatible with }q
 \quad\Longrightarrow\quad i\in a\cap\kappa.
\]
This is the semimaster assertion, allowing partial tables.
For the usual formulation take \(X=H_\Theta\) for sufficiently
large regular \(\Theta\). Intersect with the club of countable
elementary submodels containing the forcing and closed under
forming decision tables for names for countable ordinals.

Suppose the asserted club does not exist. Fix \(p\) by pressing
down on stationary failures and
reflect them to \(Y\) of size \(\kappa\) containing \(\kappa\)
by (iii) with the full target. For a bijection \(\kappa\to Y\)
the indices of initial images in the reflected family are
stationary. They stay stationary in an extension through \(p\).
Hence there is a sample \(z\) on \(X\) closed under evaluation
of its coherent tables at this generic with \(a=z\cap Y\) one of
the old failures. Indeed the initial images still form a club on
\(\ct Y\), and clubs project to sets containing clubs. Since the
traces of \(a,z\) agree, every evaluated table in \(a\) takes
its value in \(a\). The generic thus misses the old set of
conditions witnessing violations for \(a\). A condition in it
has no extension witnessing a violation, by the dense alternative.
Refine together with \(p\), contradicting failure.
\end{proof}

\clearpage
\section{The full-\texorpdfstring{\(\ZFC\)}{ZFC} presentation and the limits of \texorpdfstring{\((*)\)}{(*)}}\label{boundary}

\begin{proof}[Completion of Theorem~D]
Let \(R\) be the common \(L(\RR)\), literally the same by induction
on its levels from the common reals and ordinals. For every
\(\Pmax^R\)-generic \(t\) over \(R\), the extension \(R[t]\)
has the common reals, first uncountable \(\kappa\), next cardinal
\(\gamma\), and no \(\kappa\)-listing of the reals. For \(g\)
this follows from equality of the subsets of \(\kappa\) with
\(W\). Such subsets code both wellorders of subsets of \(\kappa\)
and \(\kappa\)-lists of reals by ordinal pairing. For arbitrary \(t\) apply cone homogeneity in
\(R\) to these assertions with the indicated ground ordinals as
parameters. Apply it also to the assertion that every real belongs
to the ground set of reals, which holds in \(R[g]\).

In fact let \(X\) be any transitive \(\ZF\) world with this \(R\)
and a listing of its reals by its first uncountable. Its first
uncountable is \(\kappa\) by real coding of countable wellorders.
For every such \(t\in X\), the code of a listing gives a subset
of \(\kappa\) in \(X\) missing from \(R[t]\). Otherwise the
listing could be decoded there. This excludes every possible
witness in \(M,C\). In \(C\) we may use \(t=g\) itself. Since
\(\pow(\kappa)^{R[g]}=\pow(\kappa)^W\), a new subset of
\(\kappa\) has entered \(C\) although no new real has.
\end{proof}

\phead{Which choices can vary}
One can fix the presenting site of \sect{site}, the leading order,
the ordinals \(\kappa,\gamma\) and the condition \(p_*\) before
choosing the original generic \(G\). Indeed the order is computed
from the common hereditarily countable sets, and the assertions
selecting \(p_*\) in \sect{actualfilter} are forcing assertions
over \(D\). Their proof needs only one auxiliary preparation.
For each original presenting generic, take any leading generic
through \(p_*\) over its restoration. The countability argument
in \sect{mixed} supplies compatible second restorations.
For these restorations the proofs require the indicated common
cuts, rank bounds and projection properties, including genericity
across the two sides. They apply to every such choice
\cite[\texttt{Joint1093.all}, \texttt{Joint1093.Marked}]{Formal}.
Once \(W\) is fixed, every companion selected as in \sect{selected}
works. The bound for its second forcing can depend on the first
generic. No comparison of measures for an arbitrary CH extension
has been used.

\Needspace{22\baselineskip}
\phead{Two comparisons}
The following distinctions summarize the roles of the three
universes. In the last row the families are those of \eqref{fiber}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.235\linewidth}p{.328\linewidth}p{.361\linewidth}@{}}
\toprule
 & \textbf{Across \(M\) and \(W\)} & \textbf{From \(W\) to \(C\)}\\
\midrule
Relation & Incomparable, with intersection \(D\) &
\(W\) is a definable ground of \(C\)\\
Continuum & \(\aleph_1\) in \(M\), \(\aleph_2\) in \(W\) &
\(C\) counts \(\omega_2^W\) as having size \(\aleph_1\)\\
Games & For each shared game the referee winner in \(D\) wins on both sides &
Every old game keeps its outcome, including no winner\\
Strategies & No shared winning strategy in the game of \cor{strategy} &
Every old winning strategy still wins\\
Full-\(\ZFC\) \((*)\), \sect{order} & Fails in \(M\), witnessed by \(g\) in \(W\) &
The old \(g\) remains in \(C\), where \((*)\) fails\\
Forcing axioms & \(\PFA\) holds in \(W\) and fails in \(M\) &
\(\PFA\) fails again in \(C\)\\
Normal measures & Large families over each realized trace and rank on each side &
The lift identifies whole families and preserves their sizes\\
\bottomrule
\end{tabular}
\end{center}

The enumeration from the opening question can thus be located
precisely. Its code is outside the part of \(C\) generated over
\(L(\RR)\) by the old witness. The reasons for victory in the
common games remain in \(D\), below both restorations.

\clearpage
\section{Generic absoluteness with parameters}\label{absolute}

The alphabet \(\omega_1\) of \cor{strategy} lies outside
Theorem~E(ii). Here we begin with hereditarily countable
alphabets, such as \(\omega\). A new real may be a new play.
How can a set of old plays decide its outcome? We first answer
this for canonical payoffs. We then use a game on pairs of integers
to describe membership in any transitive set listed by Baire space. This reduces
the full parameter assertion to the result for payoffs.

We prove Theorem~E for any countable transitive \(B\models\ZFC\)
with unboundedly many extendibles. Fix a set-generic extension
\(Y=B[h]\) and write \(J=N^B\), \(K=N^Y\). Both here and after
further set forcing we have the same large cardinal hypothesis.
Indeed, above the rank of the forcing, extendibility embeddings at
sufficiently high ranks fix the order and lift with the same generic.
Taking the initial rank high enough to contain names for the desired
rank of the extension and restricting the lift gives the required
rank embeddings as in~\cite[\S23]{V3}. The comparison below
follows~\cite{Transport}.

\subsection{Interpreting a payoff}\label{trees}

For a tree \(T\) of finite sequences of pairs from \(X\times\nu\),
where \(\nu\) is an ordinal, write
\[
 \pr[T]^Y=\{u\in(X^\omega)^Y:\exists v\in(\nu^\omega)^Y\
       \forall n<\omega\ (u\res n,v\res n)\in T\}.
\]
Here a pair of strings of equal length stands for their pointwise
pairing. A \emph{complementing pair} for \(A\) in \(B\) consists
of trees \(T^+,T^-\) in \(B\), possibly with different witness
ordinals, projecting there to \(A\) and its complement in \(X^\omega\).
It \emph{covers} \(Y\) if the projections together exhaust
\((X^\omega)^Y\).

If \(X,A\in J\), \(X\ne\varnothing\) and \(A\subseteq X^\omega\),
we can ask one such pair to cover any prescribed finite list of
set-generic extensions of \(B\). Take a single ordinal bounding the
sizes of their forcing orders in \(B\) and apply
\cite[Theorem~C(i)]{V3}. Iterated extensions count here by the
two-step iteration theorem. The word space in \(J\) is the one in
\(B\) by countable closure.

Disjointness persists without a size bound. The tree of a word
with simultaneous witnesses for opposite signs has no branch
in \(B\), so a ground ordinal ranking prevents a branch in any
extension. This also works with the positive tree of one pair
and the negative tree of another for the same \(A\). Thus
\[
                         A^Y=\pr[T^+]^Y
\]
is independent of the covering pair for the given alphabet and
agrees with \(A\) on old words. For the moment we keep \(X\)
understood. A pair covering a further extension \(Z\) covers \(Y\)
as well. Indeed, if a word in \(Y\) had no witness of either sign,
the two trees over that word would have rankings in \(Y\).
These would still rule out both signs in \(Z\). Consequently we may use the same pair first over \(B\)
and then over \(Y\), where it represents \(A^Y\).

\begin{lemma}\label{payofftruth}
Suppose the alphabets \(X_i\) are nonempty and hereditarily
countable in \(B\), and \(A_i\in J\) are payoffs on them,
for \(i<n<\omega\). Then \(A_i^Y\in K\) and, for every expanded
formula \(\varphi\),
\[
 \Ber^B\models\varphi(A_0,\ldots,A_{n-1})
 \quad\Longleftrightarrow\quad
 \Ber^Y\models\varphi(A_0^Y,\ldots,A_{n-1}^Y).
\]
In particular, the same payoff presented on different such
alphabets has the same image.
\end{lemma}

\begin{proof}
In any exterior under consideration, the hereditarily countable
sets are the same as in its canonical model. Indeed a real coding
a countable well-founded extensional relation with a marked point
is in the model by countable closure. Collapsing there recovers
the marked set with its countable presentation. The converse follows
by inclusion. In particular \(X_i\in J\).

Choose an extendible \(\delta\) in \(B\) above the rank of the
forcing with its order, still extendible in \(Y\). Apply the tower
comparison of \sect{start} separately over \(B\) and \(Y\) at
\(\delta\)~\cite[Theorem~2.3(3)--(4)]{BIMT}. We get elementary
embeddings and associated \(\ccol\delta\)-extensions
\(P\) of \(B\) and \(Q\) of \(Y\) with
\[
   i:B\to R,\quad \Ber^R=\Ber^P,\qquad
   j:Y\to S,\quad \Ber^S=\Ber^Q .
\]
The two collapses are separate. We require neither a common
generic nor agreement of the two embeddings on the ordinals.
The embeddings fix the alphabets pointwise and as sets, since
they fix countable well-founded codes and their collapses.

Choose for each payoff a pair covering \(Y,P,Q\) simultaneously.
Denote one entry
by \(A\), its alphabet by \(X\) and the pair by \(T^+,T^-\).
The key identities are
\begin{equation}\label{oldtree}
           i(A)=\pr[T^+]^P,\qquad j(A^Y)=\pr[T^+]^Q .
\end{equation}
In particular the tree on the right of each equality is the
\emph{original} tree.

Indeed \(R\) and \(P\) have the same words on \(X\).
The whole word space in \(B\) belongs to \(J\) by countable
closure and the power set axiom there. Its image is the word
space of \(R\), canonical in \(R\) by elementarity and hence in
\(P\). Conversely, every word in \(P\) is in its canonical
model by countable closure, hence in \(R\). For such a word
\(u\), let \(v\) witness one sign in \(P\). Every finite node
\((u\res n,v\res n)\) is an old object. Its image is a node of
the corresponding image tree, with the same word coordinate
and with the witness entries moved by \(i\). Together these give
a branch over \(u\). If \(R\) saw no such branch it would have
a ranking preventing even this external branch. By elementarity
the sign decides membership in \(i(A)\). This proves the first
identity. The same argument over \(Y\) with the pair representing
\(A^Y\) proves the second, without assuming \(A^Y\in K\).

The collapses \(P,Q\) agree on every formula with parameters from
\(B\). Indeed, \(\ccol\delta\) absorbs the preceding small forcing.
Use finite conditions on \(\omega\times\delta\), with values
below the ordinal indexing the column, as in~\cite[\S10.2]{V3}.
Choose a regular uncountable \(\lambda\) in \(B\) strictly above
the size of the preliminary forcing and strictly below \(\delta\).
Split off the column collapsing \(\lambda\). Both this column alone and
the small forcing followed by this coordinate have dense sets of
size \(\lambda\) and make \(\lambda\) countable. Hence both are
equivalent to \(\scol\lambda\).
For the last fact, in the Boolean completion take a name for a
countable enumeration of the generic filter on the dense set.
Below each nonzero element there is an antichain of size \(\lambda\),
since the forcing there collapses the regular \(\lambda\).
Successively split into maximal antichains of that size deciding
the next entry. The resulting tree is dense. Each condition \(p\)
in the dense set forces its own occurrence, so some node deciding
an entry to be \(p\) lies below \(p\) in the completion.
The tree is a copy of \(\lambda^{<\omega}\).
The remaining collapse coordinates are unchanged, and weak
homogeneity of the full collapse gives the asserted agreement.

Within either collapse each projection in \eqref{oldtree} is
defined from \(X,T^+\) and its witness ordinal, all in \(B\).
First apply agreement to the assertion that the projection belongs
to the canonical model. It does on the \(P\) side, hence also on
the \(Q\) side, so \(j(A^Y)\in N^S\) and \(A^Y\in K\).
Next apply agreement to the formula obtained by defining all
these projections, relativizing the quantifiers of \(\varphi\)
to the canonical model and using the defining formula of the
club predicate. By the two expanded equalities and elementarity
of \(i,j\) this gives the displayed equivalence. Use the equality
formula on two presentations for the last assertion.
\end{proof}

\subsection{Reading a set from a game on pairs of integers}\label{decoding}

For a payoff as in \lem{payofftruth} put \(a_{B,Y}(A)=A^Y\).
The map is the identity for trivial forcing and satisfies
\(a_{B,Z}(A)=a_{Y,Z}(a_{B,Y}(A))\) by using one pair covering
the last extension. We now show why it suffices to know this
map just on the alphabet \(I=\omega\times\omega\).

\begin{lemma}\label{rootcode}
In any transitive model \(J\) of \(\ZF\), the members of
\(\mathcal H(J)\) are exactly the objects decoded by the following
rule. A payoff \(A\) on \(I\) decodes \(x\) if there exist a
transitive set \(T\) and a surjection \(f:\mathcal B\twoheadrightarrow T\)
such that
\[
  f(\mathbf 0)=x,\qquad
  \bigl(\seq{(s(n),t(n)):n<\omega}\in A
          \ \Longleftrightarrow\ f(s)\in f(t)\bigr)
             \quad(s,t\in\mathcal B),
\]
where \(\mathbf 0\) is the constant zero stream. Each successful
code has a unique value. Both the decoding relation and its range
\(\mathcal H(J)\) are sets in \(J\).
\end{lemma}
\begin{proof}
Work in \(J\). Given \(x\in T\) and a listing as above,
interchange \(\mathbf 0\) with one preimage of \(x\), and form \(A\)
by separation. The converse is immediate. For uniqueness let
\(f,g\) realize the same code. We show \(f(t)=g(t)\) by induction
on \(f(t)\), treating all names for each value at once. We have
\[
 f(t)=\{f(s):f(s)\in f(t)\},\qquad
 g(t)=\{g(s):f(s)\in f(t)\}.
\]
The two ranges are transitive, the listings are onto, and the
code gives the same indices \(s\) for both sets. The induction
hypothesis identifies the corresponding entries. This proves
uniqueness even when objects have many names. The rule is a
single formula of set theory. Separate the successful codes
from \(\pow(I^\omega)\) and use replacement to obtain the
decoding table and its range.
\end{proof}

\begin{proof}[Proof of Theorem~E]
For \(x\in\mathcal H(J)\) take any code \(A\) for \(x\) in \(J\).
Define \(e_{B,Y}(x)\) to be the value in \(K\) of \(a_{B,Y}(A)\).
Indeed, the assertion that a code succeeds transfers by
\lem{payofftruth}. For two codes of \(x\), transfer the assertion
that they have a common value. Uniqueness in \lem{rootcode} makes
the definition independent of the choice of code. For any finite
tuple, express \(\varphi\) of its entries by existentially binding
their decoded values and imposing \(\varphi\) on those values.
Apply \lem{payofftruth} with the codes as parameters. This gives
(i), including injectivity by equality. The same codes give (iii)
by the corresponding identities for \(a\).

\phead{The graph in the extension}
Individual values in \(K\) do not by themselves give a graph
in \(Y\). To evaluate all codes at once put
\(L=\pow(I^\omega)^J\). In \(J\) form one payoff on \(L\times I\)
accepting precisely the words
\[
                   \seq{(A,u(n)):n<\omega},\qquad
                   A\in L,\quad u\in A .
\]
Its alphabet may be large. Theorem~C(i) of~\cite{V3} still
gives a pair in \(B\) covering \(Y\). For each old \(A\), pull
both trees back along \(i\mapsto(A,i)\), keeping the witness
coordinate. On each finite node this simply inserts the tag
\(A\) in every position. The resulting pair represents \(A\)
and covers \(Y\). Its positive projection is therefore
\(a_{B,Y}(A)\). In \(Y\), replacement using the one tagged tree
gives the graph on \(L\). Compose this relation with the inverse
of the decoding table of \(J\) at the input and the decoding table
of \(K\) at the output. Both tables belong to \(Y\), and the
result is exactly the required graph.

\phead{Which payoffs are parameters}
Every hereditarily countable object of \(B\) lies in
\(\mathcal H(J)\), by the countable presentation in \(J\)
used in \lem{payofftruth}. Now let \(X\) be any such nonempty
alphabet, \(A\in J\) a payoff on it. In \(J\) start with a
countable transitive set containing \(X\) and \(\omega\) as
elements. Twice adjoin all unordered pairs of elements, allowing
repetition. The result is still countable and transitive and
contains every ordered pair \((n,x)\) for \(n<\omega,\ x\in X\).
Adjoin all word graphs on \(X\) as elements and then \(A\) as
one more element. Transitivity persists, and Baire space lists
the resulting set. Indeed, apply an enumeration of \(X\)
coordinatewise to list the words, reserving separate first digits
for the countable set and for \(A\). Thus \(A\in\mathcal H(J)\).
If \(F\) is a code for \(A\), transfer the assertion that \(F\)
decodes \(A\) with \emph{both} payoffs as parameters. Uniqueness
gives \(e_{B,Y}(A)=a_{B,Y}(A)\), as required.

\phead{Fixation}
The empty set, each natural number and \(\omega\) are fixed by
(i) and their definitions. Induct on membership to fix every
hereditarily countable \(x\). If \(x\ne\varnothing\), take in
\(J\) a surjection \(f:\omega\to x\). Its graph is hereditarily
countable and hence an allowed parameter. Transfer surjectivity
and each equation \(f(n)=y\). By induction each \(y\in x\) is
fixed, so the range of the transferred function is exactly \(x\).
This proves (ii).

Theorem~A gives \(J=D\) for \(B=M,W,C\), including every
companion allowed in \sect{selected}. Thus the domain is the same
in all three applications.
\end{proof}

\subsection{Winning against new plays}\label{newplays}
For \(X,A\) as in Theorem~E(ii), every old ordinary winning
strategy wins for \(e_{B,Y}(A)\) even against new plays.
Its graph is hereditarily countable by countability of the histories
and hereditary countability of \(X\). Thus (ii) fixes the strategy
and \(X\). Transfer the winning assertion by (i). Each canonical
model sees all its exterior's plays on \(X\)~\cite[Proposition~2.4]{BIMT}.

For example, let I win if after opening she always copies II's
preceding bit. If II plays a new real and I copies, their play
is new, hence absent from the old payoff. It belongs to the
transported payoff, defined by the same rule by Theorem~E(i).

From \(W\) to \(C\) no new plays on integer pairs appear. Codes
are unchanged and both decoders use \(D\), so \(e_{W,C}\) fixes
\(\mathcal H(D)\) pointwise. As the continuum falls, every old
winning strategy survives. Across \(M,W\) even a common winner
may need different strategies (\cor{strategy}).

\clearpage
\section{Provenance}\label{provenance}

OpenAI Codex, including GPT 6.3 Astra, developed the proofs,
prepared the manuscript and produced the Lean formalization.
Serafim Batzoglou directed the investigation.

No independent human verification of the mathematics is claimed.

\phead{Mathematical sources}
Taranovsky~\cite{Tar} proposed the referee game and the homogeneous
forcing approach to determinacy with choice. The Berkeley Inner
Model Theory Group introduced the canonical model, proved its
invariance and representation theorems and obtained determinacy
for real moves there~\cite{BIMT}. Their transfer criterion for a
given alphabet~\cite[Theorem~3.2]{DetCon} assumes determinacy,
an ultrafilter hypothesis for the quasi-club filter and full
elementarity of the associated generic ultrapower. For the
designated \(D\) we use \cite[Proposition~16.3 and \S17]{V3}.
The comparison results there build on Goldberg's work without
choice~\cite{Gold} and the Berkeley group's least-point ordering
\cite[Proposition~3.2]{BIMT}. The latter ordering alone does
not identify the Ketonen order.

Woodin introduced \(\Pmax\) and \((*)\)~\cite{Woodin}. We use
the full-\(\ZFC\) presentation in \sect{order}. The restoration
adapts Woodin's class collapse method, and the tower analysis
uses Poveda's method as developed in
\cite[2.17, 2.19, 2.31 and proof of 3.11]{BIMT}. See also
\cite[\S26]{V3} for the earlier tree construction.

\phead{The comparison arguments}
The original restoration and the CH companion come from~\cite{V3}.
We construct \(W\) over the original \(D\), prove the forcing
axioms of Theorem~D there and compare the two restorations.
Their intersection yields the sharp distinction in \cor{strategy}.
The adaptation of the symmetry argument to \(W\) meets the size
hypothesis of \cite[Theorem~23.4]{V3} for every realized family.
Beyond the binary case of \cite[\S24]{V3}, Theorem~E gives
coherent transport of parameters in \(\mathcal H(D)\) with
preservation of expanded truth.

\bigskip
\noindent{\large\bfseries\color{ink}Sources for the written proof of the construction}\par
\smallskip
\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}@{\hspace{.02\linewidth}}>{\raggedright\arraybackslash}p{.68\linewidth}@{}}
\toprule
\textit{Step in the proof} & \textit{Input}\\
\midrule
Starting model, \sect{site} & Berkeley invariance and representation~\cite[\S2]{BIMT} and the restoration of~\cite[\S\S11--17]{V3}.\\
Preparation, \sect{auxiliary} & Martin's Maximum~\cite{FMS}, the method of \cite[2.12--2.14]{AS} and the full-\(\ZFC\) dense-hit theorem~\cite{Formal}.\\
Long lists, \sect{choice} & Tower comparison~\cite[\S2]{BIMT}, representatives and union games~\cite[\S\S15--16]{V3}, Larson's theorem~\cite{Array} and the inner power calculation~\cite{Formal}.\\
The two restorations, \sect{mixed} & The iteration of~\cite[\S\S12--14]{V3} and the common cuts and projections of \texttt{Split}~\cite{Formal}.\\
Measures, \sect{pair} & Trace capture~\cite[Proposition~3.1]{BIMT} and binary symmetry~\cite[\S20]{V3}.\\
The CH companion, \sect{selected} & Theorems~23.1 and 23.4 of~\cite{V3}, the mantle theorem~\cite{Usuba} and ground definability~\cite{FHR}.\\
Forcing axioms, \sect{transfer} & The canonical maps and decision tables of \texttt{Sim}~\cite{Formal} and the marked iterations of \sect{auxiliary}.\\
Strategies, \cor{strategy} & The common plays and intersection of Theorem~A, the fine measure of Theorem~B(iv) and the comparison in~\cite{Gap}.\\
Parameters, \sect{absolute} & The Berkeley tower comparison~\cite[Theorem~2.3]{BIMT}, the payoff theorem~\cite[Theorem~C]{V3} and the decoding argument of~\cite{Transport}.\\
\bottomrule
\end{tabular}\par
\endgroup

\clearpage
\section{Formal verification in Lean}\label{verification}

The main issue in formalizing the comparison is the order of the
quantifiers. Separate existence proofs for the different conclusions
would leave open whether the same \(W\) works throughout. The Lean~4
theorem
\begin{center}
\texttt{CanonicalContinuum.Round1093.actual}
\end{center}
takes the \VP\ hypothesis of \sect{start} and produces one system of
witnesses. The worlds are transitive sets. In particular, the
quantifiers in a statement about the continuum in \(W\) range over
\(W\), even though externally \(W\) is countable.

\phead{Reading the statement}
In \texttt{Round1093/Actual.lean}, first read the four local
definitions of \(M,E,W,C\). The same \(D,g,H\) occur in the
definition of \(W\) and in the conclusions about \(C\). The
following guide gives the principal assertions to unfold.

\medskip
\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.25}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}@{\hspace{.025\linewidth}}>{\raggedright\arraybackslash}p{.705\linewidth}@{}}
\toprule
\textit{Result} & \textit{Where to look in the formal statement}\\
\midrule
Theorems A and B & \texttt{PairedRestorations}, \texttt{Public} and \texttt{Selected1093.Preserved} give the common structure, intersection, games and five conclusions.\\
\cor{strategy} & \texttt{OnTuple} includes \texttt{Satisfies}. The final existential chooses one strategy in \(W\) before quantifying over the selected companions.\\
Theorem C & \texttt{Selected1093.Coding} records the construction. \texttt{Preserved} includes the comparison of whole families of measures.\\
Theorem D & The two \texttt{Pmax.Witness} clauses use the same \(g\). See also \texttt{Sim.Vopenka1093.Result} and \texttt{ScopeAudit.OnOldSamples} for the forcing assertions at \(W\).\\
Theorem E and \sect{newplays} & In \texttt{OnTuple}, unfold \texttt{Extensions} and \texttt{Absolute} for the parameter domain, expanded truth, composition and winning against new plays.\\
\bottomrule
\end{tabular}\par
\endgroup

\medskip
\phead{Independent checks}
The checkers received a file containing formal statements, proof
terms and their dependencies. This export contained \(45{,}620\)
declarations for fourteen designated results. Of these declarations, \(44{,}418\) are reachable
from the joint theorem, including the theorem itself. The exported
types and proof terms were compared with the Lean environment.
Lean's kernel, Nanoda and Doppio each accepted the export. Each
rejected a second copy in which the proof of the joint theorem had
been replaced by a term of the wrong type. Recomputing the dependencies
gave only the standard Lean axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The \VP\ cardinal is a hypothesis of the theorem.

These checks concern the formal statements and their proofs.
For example, the proof of \cor{strategy} in the text assigns a least
reply index to each ordinal. The formal proof instead constructs a
sample with a missed member. Comparing the statements and reading
the arguments in the text remain mathematical tasks.

\medskip
\noindent The accompanying repository contains the manuscript, Lean
sources, build instructions and verification records.\par
\smallskip
\centerline{\small\href{https://github.com/SerafimBatzoglou/fixed-canonical-continuum}{\texttt{github.com/SerafimBatzoglou/fixed-canonical-continuum}}}

\end{document}